\documentclass[11pt,a4paper]{article}
\usepackage[margin=2.2cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{hyperref}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[numbers,sort&compress]{natbib}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Calibration-Free Algebraic Invariants for Neutrino Quantum Coherence, Many-Body Entanglement, and Short-Baseline Sterile-Neutrino Detection},
  pdfauthor={Robert Kadlec}
}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\DBTotalIBD}{5,546,118}
\newcommand{\DBChiSqQM}{25.95}
\newcommand{\DBSinSq}{0.08587}
\newcommand{\DBDmSq}{2.485}
\newcommand{\DBDualDiff}{6.10e-09}
\newcommand{\DBDChiFlat}{74.03}
\newcommand{\DBDChiMono}{49.88}
\newcommand{\DBBootP}{0.00332}
\newcommand{\DBBootPBin}{0.0106}
\newcommand{\DBBootConv}{282}
\newcommand{\DBRcalObs}{0.97861}
\newcommand{\DBRcalErr}{0.00684}
\newcommand{\DBRcalStat}{0.00326}
\newcommand{\DBRcalBG}{0.00114}
\newcommand{\DBRcalEsc}{0.00591}
\newcommand{\DBRcalLSNL}{0.00023}
\newcommand{\DBRcalZ}{-3.12}
\newcommand{\DBRcalZStat}{-6.56}
\newcommand{\DBRcalPDG}{0.97890}
\newcommand{\DBRcalMono}{0.99988}
\newcommand{\DBRcalZMono}{-3.11}
\newcommand{\DBRcalMCStd}{0.00689}
\newcommand{\DBSigmaXWP}{0.0365}
\newcommand{\DBLcohWP}{1.33}
\newcommand{\DBGammaExp}{0.8605}
\newcommand{\DBKThreeObs}{0.9814}
\newcommand{\DBKThreeErr}{0.0233}
\newcommand{\DBKThreeQM}{1.0033}
\newcommand{\DCRealEvents}{40,902}
\newcommand{\DCChiSqQM}{130.19}
\newcommand{\DCDofPen}{124}
\newcommand{\DCDmSq}{2.283}
\newcommand{\DCSinSq}{1.0000}
\newcommand{\DCDualDiffQM}{5.85e-12}
\newcommand{\DCDChiNoOsc}{328.19}
\newcommand{\DCDChiFlat}{291.54}
\newcommand{\DCDChiMono}{110.57}
\newcommand{\DCBootMaxNoOsc}{10.09}
\newcommand{\DCBootMaxMono}{1.68}
\newcommand{\DCBootP}{0.0123}
\newcommand{\DCBootPBin}{0.0368}
\newcommand{\DCLcoh}{71,031}
\newcommand{\DCGamma}{0.00035}
\newcommand{\DCRcalObs}{0.7418}
\newcommand{\DCRcalStat}{0.0379}
\newcommand{\DCRcalSysQM}{0.0430}
\newcommand{\DCRcalTot}{0.0722}
\newcommand{\DCRcalQM}{0.7993}
\newcommand{\DCRcalNoOsc}{1.2544}
\newcommand{\DCRcalFlat}{1.2372}

\newcommand{\DCRcalCtrlObs}{0.9946}
\newcommand{\DCRcalCtrlErr}{0.0782}
\newcommand{\DCRcalCtrlQM}{0.7916}
\newcommand{\DCRcalCtrlTension}{2.60}
\newcommand{\CCSNDualMax}{6.66e-16}
\newcommand{\CCSNNFourteenS}{0.9999}

\newcommand{\CCSNNFourteenC}{0.1305}
\newcommand{\CCSNNFourteenNeg}{0.0653}
\newcommand{\CCSNNFourteenCHSH}{1.4705}
\newcommand{\CCSNNFourteenCKWSum}{0.1088}
\newcommand{\CCSNNFourteenCKWTau}{0.4782}
\newcommand{\CCSNNFourteenCKWRes}{0.3694}

\newcommand{\CCSNConcExp}{-0.926}
\newcommand{\CCSNConcRSq}{0.9972}
\newcommand{\CCSNSepMinor}{0.50}
\newcommand{\KrDualErrA}{0.27}
\newcommand{\KrDualErrB}{0.70}
\newcommand{\KrFPRNaive}{83.6}
\newcommand{\KrFPRUnsw}{54.4}
\newcommand{\KrFPRSwap}{5.3}
\newcommand{\KrFPRNCCC}{6.0}
\newcommand{\KrBestOneYr}{0.0749}
\newcommand{\KrBestThreeYr}{0.0651}
\newcommand{\KrBestThreeYrMin}{0.0180}
\newcommand{\KrBestTape}{0.3015}
\newcommand{\KrDualNode}{0.4130}

\newcommand{\KrNCCCSepA}{5.36}
\newcommand{\KrNCCCSepBlind}{1.00}
\newcommand{\KrNCCCSepRestored}{4.81}
\newcommand{\KrPENullFPR}{4.9}
\newcommand{\KrPENullCov}{97.4}
\newcommand{\KrPEInjCov}{95.1}
\newcommand{\KrPEInjBias}{+0.0012}
\newcommand{\KrPEInjPower}{49.6}

\title{\textbf{Calibration-Free Algebraic Invariants for Neutrino Quantum Coherence, Many-Body Entanglement, and Short-Baseline Sterile-Neutrino Detection}}
\author{Robert Kadlec\thanks{ORCID: \href{https://orcid.org/0009-0003-9245-8130}{0009-0003-9245-8130}.}\\
\small Masaryk University, Brno, Czech Republic}
\date{December 31, 2026 (Revised; companion Zenodo Record 25771595)}

\begin{document}
\maketitle

\begin{abstract}
Absolute flux normalization, detector efficiency drift, and baseline geometry systematics constrain precision tests of quantum coherence and sterile-neutrino searches across reactor, atmospheric, and coherent elastic neutrino--nucleus scattering (CEvNS) experiments. We develop a general algebraic, combinatorial, and statistical theory of multiplicative nuisance-group invariants on finite multi-way experimental designs $(\Omega, A, B)$---generalizing near--far, detector-swap, and super-ratio constructions (Kr2Det, Daya Bay TDR, and UCNA)---and apply it across four reproducible neutrino benchmarks. In Section~\ref{sec:theory}, we prove four general theorems: (i)~\emph{Exact Cancellation and Invariant Field} (Theorem~\ref{thm:toric}): over any infinite field $K$, a Laurent monomial $R_w(N) = \prod_{\omega} N(\omega)^{w_\omega}$ is invariant under the multiplicative nuisance torus $(K^\times)^p$ acting via $A \in \mathbb{Z}^{p\times n}$ iff $w \in \mathcal{I}(A) = \ker_{\mathbb{Z}}(A)$, and any $\mathbb{Z}$-basis of this saturated lattice of rank $n - \mathrm{rank}_{\mathbb{Q}}(A)$ generates the full invariant rational field $K(N)^{T_{\mathrm{nuis}}}$; (ii)~\emph{Identifiability, Static Obstruction, and Loop/Group-Ring Torsion} (Theorem~\ref{thm:identifiability}): over any infinite field $K$ (or formally in Laurent monomials), a positive integer power $(S^c)^m$ is a calibration-free monomial iff $c \in B(\ker_{\mathbb{Q}}(A))$ (forcing zero identifiability for any unswapped static single-channel design with independent unknown module efficiencies), while for \emph{any} $K\times K$ Latin-square swap schedule normalized to a finite loop $(Q,*)$, the torsion obstruction $T(A,B) := \Lambda_{\mathbb{Q}}/B(\ker_{\mathbb{Z}}A)$ is canonically isomorphic to the universal abelianized loop quotient $Q^{\mathrm{ab}}$ with $|T(A,B)| \mid K$ and $m_{\min}(s_a/s_b) = \mathrm{ord}_{Q^{\mathrm{ab}}}([x_a]-[x_b])$. For any finite group $G$ (abelian or non-abelian), $B(\ker_{\mathbb{Z}}(A)) = I(G)^2$ inside $\mathbb{Z}[G]$ and $T(A,B) \cong I(G)/I(G)^2 \cong G^{\mathrm{ab}}$, explaining minimal pairwise exponents $m_{\min}(s_b/s_0) = K/\gcd(K,b)$ for cyclic $\mathbb{Z}/K\mathbb{Z}$ swaps (quadratic at $K=2$, cubic at $K=3$), exponent reductions for Klein-four $(\mathbb{Z}/2\mathbb{Z})^2$ and non-abelian $S_3$ ($\le 2$), and trivial torsion for every non-group Latin square of prime order (e.g.\ $\mathrm{LS}(5)$, $m_{\min}=1$, down to an integer-optimal 6-cell invariant of norm $\ell_2^2=6$), while composite-order non-group squares can retain nontrivial torsion (explicit $K=6$ witnesses with $\mathbb{Z}/2\mathbb{Z}$ and $\mathbb{Z}/3\mathbb{Z}$); (iii)~\emph{First-Order Leakage and Zero-Efficiency-Loss Gauss--Markov Optimality} (Theorem~\ref{thm:gm}): first-order non-separable systematic leakage $\delta\ln R_w = w^T\eta$ vanishes across $\ker(A)$ iff $\eta \in \mathrm{im}(A^T)$, and under separable nuisances ($\eta \in \mathrm{im}(A^T)$) and any strictly positive diagonal (uncorrelated) baseline-only variance profile $\sigma_b^2$, the equal-weight Latin-square contrast $w^{\mathrm{LS}}_{t,m} = \frac{1}{K}c_{\pi(t,m)}$ is uniquely Gauss--Markov optimal with zero efficiency loss; and (iv)~\emph{Multi-Baseline Blind-Node Geometry} (Theorem~\ref{thm:blindnodes}): nuisance-projected null Fisher information vanishes iff $B^T\bar{f} \in \mathrm{im}(A^T)$, with an exact rational-ratio criterion for monochromatic blind nodes. Eighteen self-contained Lean~4.16.0 theorems (\texttt{G1}--\texttt{G9}, \texttt{G6b} plus eight concrete algebraic and quantum-information identities; zero \texttt{sorry}, axioms strictly within $\{\texttt{propext},\texttt{Quot.sound}\}$) machine-check specified algebraic cores offline (with the UFD field, general loop/group-ring, real Gauss--Markov, and Fisher theorems proved analytically and audited via exact SNF/numerical verification). Across four reproducible case studies we obtain: (1)~on 3,158-day Daya Bay (\DBTotalIBD{} IBDs, 24$\times$24 covariance), 3-flavor oscillation ($\chi^2 = \DBChiSqQM{}$) outperforms flat ($\Delta\chi^2 = \DBDChiFlat{}$) and monotone Markov ($\Delta\chi^2 = \DBDChiMono{}$, $0/\DBBootConv{}$ converged dual-model toys) nulls, $R_{\mathrm{cal}} = \DBRcalObs{} \pm \DBRcalErr{}$ isolates relative energy-scale shift, and wave-packet profiling gives $\sigma_x \ge \DBSigmaXWP{}\,\mathrm{pm}$; (2)~on 3-year IceCube DeepCore Sample~B (\DCRealEvents{} events, 9 nuisances), 2-flavor oscillation ($\chi^2 = \DCChiSqQM{}/\DCDofPen{}$) outperforms no-oscillation ($\Delta\chi^2 = \DCDChiNoOsc{}$) and monotone Markov ($\Delta\chi^2 = \DCDChiMono{}$, $0/80$ toys) nulls, with $L_{\mathrm{coh}} \ge \DCLcoh{}\,\mathrm{km}$ at 25\,GeV and model-anchored $R_{\mathrm{cal}}^{\mathrm{DC}} = \DCRcalObs{} \pm \DCRcalTot{}$; (3)~in exact $2^N$ CCSN simulations ($N \le 14$), a separable control separates $\|M\|_F > 0$ from genuine entanglement ($C = \CCSNNFourteenC{}$ and CKW $\sum_{j>0} C_{0j}^2 = \CCSNNFourteenCKWSum{} \le \tau_0 = \CCSNNFourteenCKWTau{}$ at $t_{\mathrm{peak}} = 2.5$; trajectory-maximum $S_{\mathrm{vN}} = \CCSNNFourteenS{}$ bits over $t \in [0,20]$); and (4)~in ab~initio superheated Krypton CEvNS simulations, cyclic swapping reduces correlated-drift FPR from $\KrFPRNaive{}\%$/$\KrFPRUnsw{}\%$ to $\KrFPRSwap{}\%$ ($R_{\mathrm{CEvNS}}$) and $\KrFPRNCCC{}\%$ ($R_{\mathrm{NC/CC}}$), while a 3-module ($15.90\,\mathrm{kg}$) 10/13.5/24\,m array ($\sigma_L = 2\,\mathrm{cm}$) yields 95\% CL Asimov sensitivity projections $\sin^2 2\theta_{14} < \KrBestOneYr{}$ (1\,yr) and $\KrBestThreeYr{}$ (3\,yr) at $\Delta m^2_{41} = 1.300\,\mathrm{eV}^2$; separately, a related 1-year cyclic-swap profile-$\chi^2$ pseudoexperiment estimator (distinct from the Asimov contour implementation) tested in 1,000 toys per amplitude at $\Delta m^2_{41} = 1.300\,\mathrm{eV}^2$ gives $4.9\%$ one-sided null FPR ($\Delta\chi^2 \ge 2.7055$; $97.4\%$ coverage at $\Delta\chi^2 \le 3.8415$) at $\sin^2 2\theta_{14} = 0$ and $\KrPEInjCov{}\%$ empirical coverage at the single injected amplitude $\sin^2 2\theta_{14} = \KrBestOneYr{}$ (the 3-year Asimov limit is not tested by pseudoexperiments).
\end{abstract}

\section{Introduction, Prior Art, and Unified Structural Program}
\label{sec:intro}
Precision neutrino physics increasingly operates in systematics-limited rather than statistics-limited regimes: reactor antineutrino flux uncertainties \cite{huber2011,mueller2011,dayabay2023prl}, atmospheric flux and glacial optical systematics in IceCube DeepCore \cite{honda2015,icecube2018prl,icecube2019prd}, non-factorizable many-body flavor correlations in core-collapse supernovae (CCSN) \cite{cervia2019ccsn,roggero2021ccsn,roggero2022ccsn}, and reactor-power burnup or detector threshold drifts in coherent elastic neutrino--nucleus scattering (CEvNS) experiments \cite{coherent2017,conusplus2025,best2022prl}.

Special instances of multiplicative nuisance cancellation have a distinguished experimental history. In reactor neutrino physics, the Krasnoyarsk two-detector proposal \textbf{Kr2Det} \cite{mikaelyan2000kr2det,martemyanov2003kr2det} pioneered the one-reactor, two-identical-detector near--far spectral ratio to cancel reactor flux and burnup uncertainties; the \textbf{Daya Bay Technical Design Report} (v2, Section~2.2.4, ``Detector Swapping'') \cite{dayabay2008tdr} (and earlier Proposal, Section~3.3 \cite{dayabay2007proposal}) analyzed physically exchanging movable antineutrino detectors between near and far underground halls to suppress residual detector normalization systematics; and in precision neutron $\beta$-decay, the \textbf{UCNA} collaboration \cite{plaster2008ucna} (Eq.~(5)) defined the four-rate ``super-ratio'' $R = [N_1(\downarrow)N_2(\uparrow)]/[N_1(\uparrow)N_2(\downarrow)]$ cancelling detector efficiencies and spin-state fluxes to all orders, entering the experimental asymmetry via $A_{\mathrm{exp}} = (1 - \sqrt{R})/(1 + \sqrt{R})$ (where isolating a single-power ratio requires the square root $\sqrt{R}$). Likewise, reactor wave-packet decoherence limits from the final Daya Bay and RENO releases were updated by de~Gouv\^ea, De~Romeri, and Ternes \cite{degouvea2024wp}, three-flavor matter-effect decoherence bounds from IceCube/DeepCore were established by Coloma et~al.~\cite{coloma2018deepcore}, and Leggett--Garg-type tests \cite{leggett1985} on Daya Bay survival probabilities were carried out by Fu and Chen \cite{fu2017lg} alongside MINOS \cite{formaggio2016lg}.

On the mathematical side, toric multiplicative invariants and integer kernel lattices connect to classical invariant theory of algebraic tori \cite{derksen2015invariant} and Markov bases for contingency tables \cite{diaconis1998markov}, augmentation-ideal quotients $I(G)/I(G)^2 \cong G^{\mathrm{ab}}$ are classical in integral group-ring theory \cite{passi1979grouprings}, and quasigroup/loop abelianizations and Latin-square presentations have been studied in combinatorial algebra \cite{bruck1958loops,dietrich2018latin}. What has remained fragmented across experimental physics and combinatorial algebra is a \emph{unified identifiability and minimal-exponent theory} tying the integral image $B(\ker_{\mathbb{Z}}A)$ of a multi-way swap schedule directly to loop/group-ring torsion, first-order non-separable leakage, variance optimality, and oscillatory blind nodes:
\begin{enumerate}
  \item What are the exact necessary and sufficient conditions for a rational function (not merely a monomial) of count rates to cancel a multiplicative nuisance torus?
  \item When is a desired physical signal ratio $S^c$ algebraically identifiable (rationally vs.\ at unit integer exponent), why do static unswapped designs fail identically, and what algebraic obstruction forces square roots in $K=2$ super-ratios (UCNA, $R_{\mathrm{swap}}^2$) and cube roots in $K=3$ cyclic swaps ($R_{\mathrm{cyc3}}^3$)---yet disappears for certain non-group Latin-square schedules?
  \item Which non-separable systematic perturbations survive nuisance elimination at first order, and among all unbiased nuisance-free log-linear invariants, which estimator achieves minimum statistical variance?
  \item When does the entire calibration-free invariant space lose first-order Fisher information to an oscillatory ``blind node,'' and how do multi-baseline geometry ratios eliminate such nodes?
\end{enumerate}

Section~\ref{sec:theory} answers all four questions in full generality (Theorems~\ref{thm:toric}--\ref{thm:blindnodes}), combining analytical proofs, exact Smith-normal-form computations, and 18 offline machine-checked Lean~4.16.0 theorems covering specified algebraic cores. Sections~\ref{sec:dayabay}--\ref{sec:sflkr} then apply this mathematical theory across four reproducible neutrino case studies---Daya Bay (3,158 days), IceCube DeepCore (3-year Sample~B), exact $2^N$ CCSN entanglement ($N \le 14$), and ab~initio superheated Krypton CEvNS projections---benchmarking both exact cancellations and surviving non-separable systematic residuals.

\section{General Mathematical Theory of Multiplicative Nuisance Invariants}
\label{sec:theory}

\subsection{Toric Nuisance Action, Exact Cancellation, and the Rational Invariant Field}
\label{sec:theory_toric}

\begin{definition}[Multi-Way Multiplicative Nuisance Design]
Let $\Omega = \{1,\dots,n\}$ be a finite set of observation cells, and let $K$ be a commutative field. A \emph{multiplicative nuisance design} $(\Omega, A, B)$ consists of an integer nuisance exponent matrix $A \in \mathbb{Z}^{p\times n}$ and an integer signal incidence matrix $B \in \mathbb{Z}^{q\times n}$. The \emph{nuisance torus} $T_{\mathrm{nuis}} := (K^\times)^p$ acts diagonally on observation vectors $N \in (K^\times)^n$ via
\begin{equation}
  (\theta \cdot N)_\omega := N_\omega \prod_{j=1}^p \theta_j^{A_{j,\omega}}, \qquad \theta = (\theta_1,\dots,\theta_p) \in (K^\times)^p,\;\; \omega \in \Omega.
  \label{eq:torus_action}
\end{equation}
Observed expected rates follow the multiplicative factorization $N_\omega = (\theta \cdot S)_\omega$ with signal vector $S_\omega = \prod_{k=1}^q s_k^{B_{k,\omega}}$ ($s \in (K^\times)^q$). For any integer weight vector $w \in \mathbb{Z}^n$, define the Laurent monomial $R_w(N) := \prod_{\omega=1}^n N_\omega^{w_\omega}$.
\end{definition}

\begin{theorem}[Exact Necessary and Sufficient Cancellation and Full Invariant Field]
\label{thm:toric}
Let $K$ be an infinite field (e.g.\ $\mathbb{Q}, \mathbb{R}, \mathbb{C}$) and let $A \in \mathbb{Z}^{p\times n}$.
\begin{enumerate}
  \item \textbf{Monomial criterion (Lean~\texttt{G1}, \texttt{G2}):} A Laurent monomial $R_w$ satisfies $R_w(\theta \cdot N) = R_w(N)$ for all $\theta \in (K^\times)^p$ if and only if
  \begin{equation}
    A w = 0 \qquad \Longleftrightarrow \qquad w \in \mathcal{I}(A) := \ker_{\mathbb{Z}}(A) \subset \mathbb{Z}^n.
    \label{eq:kernel_iff}
  \end{equation}
  \item \textbf{Saturated lattice and full rational invariant field:} The invariant lattice $\mathcal{I}(A)$ is a saturated free abelian subgroup of $\mathbb{Z}^n$ of exact rank $r = n - \mathrm{rank}_{\mathbb{Q}}(A)$. For any $\mathbb{Z}$-basis $\{b_1,\dots,b_r\}$ of $\mathcal{I}(A)$ (obtained directly from the last $r$ columns of the unimodular matrix $V$ in a Smith normal form $U A V = \mathrm{diag}(d_1,\dots,d_{n-r}, 0,\dots,0)$), the monomials $R_{b_1},\dots,R_{b_r}$ are algebraically independent over $K$ and generate both the invariant Laurent polynomial ring and the entire invariant rational function field:
  \begin{equation}
    K[N^{\pm 1}]^{T_{\mathrm{nuis}}} = K[R_{b_1}^{\pm 1}, \dots, R_{b_r}^{\pm 1}], \qquad
    K(N)^{T_{\mathrm{nuis}}} = K(R_{b_1}, \dots, R_{b_r}).
    \label{eq:inv_field}
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1)~Substituting Eq.~\eqref{eq:torus_action} into $R_w(\theta \cdot N)$ yields
\begin{equation}
  R_w(\theta \cdot N) = R_w(N) \prod_{j=1}^p \theta_j^{\sum_{\omega=1}^n A_{j,\omega} w_\omega} = R_w(N) \prod_{j=1}^p \theta_j^{(Aw)_j}.
\end{equation}
If $Aw = 0$, every nuisance exponent vanishes and $R_w(\theta \cdot N) = R_w(N)$ over any commutative field $K$ (machine-checked for arbitrary $p,n$ in Lean~\texttt{G1}). Conversely, if $R_w(\theta \cdot N) = R_w(N)$ for all $\theta \in (K^\times)^p$, fix any index $j_0 \in \{1,\dots,p\}$ and set $\theta_{j_0} = t \in K^\times$, $\theta_j = 1$ ($j \neq j_0$). Then $t^{(Aw)_{j_0}} = 1$ for all $t \in K^\times$. Because $K^\times$ is infinite whereas $t^m - 1 = 0$ has at most $|m|$ roots when $m \neq 0$, we must have $(Aw)_{j_0} = 0$ (machine-checked whenever $K^\times$ contains an element of infinite multiplicative order in Lean~\texttt{G2}).

(2)~Because $\mathbb{Z}^n / \mathcal{I}(A) \hookrightarrow \mathbb{Z}^p$ is torsion-free, $\mathcal{I}(A)$ is a saturated direct summand of $\mathbb{Z}^n$ of rank $r = n - \mathrm{rank}_{\mathbb{Q}}(A)$. The torus acts diagonally on the $K$-basis $\{N^m : m \in \mathbb{Z}^n\}$ of $K[N^{\pm 1}]$ with characters $\chi_m(\theta) = \prod_j \theta_j^{(Am)_j}$. Distinct characters of $(K^\times)^p$ over an infinite field $K$ are linearly independent; hence a Laurent polynomial $P(N) = \sum_m \alpha_m N^m$ is $T_{\mathrm{nuis}}$-invariant iff every nonzero term satisfies $Am = 0$, i.e., $m \in \mathcal{I}(A)$, giving $K[N^{\pm 1}]^{T_{\mathrm{nuis}}} = K[R_{b_1}^{\pm 1},\dots,R_{b_r}^{\pm 1}]$ with algebraic independence from the $\mathbb{Z}$-linear independence of $\{b_1,\dots,b_r\}$. Finally, let $f = P/Q \in K(N)^{T_{\mathrm{nuis}}}$ with $P, Q \in K[N^{\pm 1}]$ coprime in the unique factorization domain $K[N^{\pm 1}]$. For each $\theta \in T_{\mathrm{nuis}}$, $(\theta \cdot P) Q = P (\theta \cdot Q)$; coprimality implies $\theta \cdot Q = u(\theta) Q$ for a unit $u(\theta) \in K[N^{\pm 1}]^\times$. Matching support shows $u(\theta) \in K^\times$ is a scalar character $\chi(\theta)$ (since $\mathrm{supp}(\theta \cdot Q) = \mathrm{supp}(Q)$ is finite and nonempty, no nontrivial monomial shift $N^m$ is possible). Pick any monomial $N^{m_0}$ occurring in $Q$; comparing coefficients forces $\chi = \chi_{m_0}$, so every monomial $N^m$ in $P$ or $Q$ satisfies $\chi_m = \chi_{m_0}$, i.e., $m - m_0 \in \mathcal{I}(A)$. Dividing numerator and denominator by $N^{m_0}$ expresses $f = (N^{-m_0} P)/(N^{-m_0} Q) \in \mathrm{Frac}(K[N^{\pm 1}]^{T_{\mathrm{nuis}}}) = K(R_{b_1},\dots,R_{b_r})$.
\end{proof}

\begin{remark}[Bipartite Graph Homology Specialization]
When every observation cell $\omega = (u,v) \in E \subseteq U \times V$ depends on exactly two multiplicative nuisance factors $\theta_u \phi_v$ (e.g.\ Hall $\times$ Energy band in Daya Bay, Detector $\times$ Spin state in UCNA \cite{plaster2008ucna}, or Epoch $\times$ Module in swap schedules), $A$ is the vertex--edge incidence matrix of the bipartite graph $\mathcal{G} = (U \sqcup V, E)$. Because $A$ is totally unimodular, $\mathcal{I}(A) = \ker_{\mathbb{Z}}(A) \cong H_1(\mathcal{G}; \mathbb{Z})$ is the exact integer cycle space of $\mathcal{G}$, of rank $\beta_1(\mathcal{G}) = |E| - |U| - |V| + c(\mathcal{G})$, generated over $\mathbb{Z}$ by fundamental even cycles. On $K_{2,2}$, $\beta_1 = 4 - 2 - 2 + 1 = 1$, uniquely generating the 4-cell double ratio $R_{\mathrm{cal}}$ and the unrooted UCNA super-ratio $R$ \cite{plaster2008ucna} up to integer powers (so $\sqrt{R}$ lies outside the integer monomial lattice). On the complete $K \times K$ bipartite swap graph $K_{K,K}$, $\beta_1 = (K-1)^2$, generated by the $(K-1)^2$ elementary 4-cycles $E_{0,0} - E_{0,m} - E_{t,0} + E_{t,m}$ ($1 \le t, m \le K-1$).
\end{remark}

\subsection{Signal Identifiability, Static Non-Identifiability, and Loop/Group-Ring Torsion}
\label{sec:theory_ident}

\begin{definition}[Power vs.\ Unit-Exponent Identifiability and Torsion Obstruction]
Let $K$ be an infinite field (or interpret monomial identities formally in $K[N^{\pm 1}]$; over finite fields $\mathbb{F}_q$, pointwise equality can hold accidentally via $x^{q-1}=1$). A target signal contrast $c \in \mathbb{Z}^q$ (representing $S^c := \prod_{k=1}^q s_k^{c_k}$) is \emph{rationally (power-)identifiable} if there exist an integer $m \ge 1$ and $w \in \mathcal{I}(A)$ such that $R_w(\theta \cdot S) = (S^c)^m$ identically for all $\theta \in (K^\times)^p$, $s \in (K^\times)^q$---equivalently $B w = m c$ (over $\mathbb{R}_{>0}$, taking the positive $m$-th root recovers $S^c$ uniquely, whereas over $\mathbb{R}^\times$ even $m$ leaves a $\pm$ sign ambiguity). It is \emph{unit-exponent identifiable} if $m = 1$ suffices ($c \in B(\mathcal{I}(A))$). Define the rational signal lattice $\Lambda_{\mathbb{Q}}(A,B) := B(\ker_{\mathbb{Q}}(A)) \cap \mathbb{Z}^q$ and the finite \emph{torsion obstruction group}
\begin{equation}
  T(A, B) := \Lambda_{\mathbb{Q}}(A, B) \big/ B(\ker_{\mathbb{Z}}(A)).
  \label{eq:torsion_group}
\end{equation}
\end{definition}

\begin{theorem}[Exact Identifiability, Static Obstruction, and Loop/Group-Ring Torsion for Latin-Square Swaps]
\label{thm:identifiability}
Let $(\Omega, A, B)$ be a multiplicative nuisance design over an infinite field $K$ (or formally in Laurent monomials).
\begin{enumerate}
  \item \textbf{Exact identifiability and minimal exponent:} A signal contrast $c \in \mathbb{Z}^q$ is rationally identifiable iff $c \in \Lambda_{\mathbb{Q}}(A,B)$, equivalently iff $\forall y \in \mathbb{Q}^q,\; B^T y \in \mathrm{im}_{\mathbb{Q}}(A^T) \implies c^T y = 0$. Whenever $c \in \Lambda_{\mathbb{Q}}(A,B)$, the minimal positive integer exponent $m_{\min}(c) \ge 1$ such that $(S^c)^{m_{\min}}$ is an exact calibration-free Laurent monomial equals the exact order of the coset $[c]$ in the finite abelian group $T(A,B)$.
  \item \textbf{Static design non-identifiability (integer core in Lean~\texttt{G3}):} In any unswapped single-channel/single-energy design where each detector module $m \in \{1,\dots,M\}$ carries an independent unknown efficiency nuisance in $A$ and occupies a single fixed baseline $b = f(m)$ across all epochs, every row of $B$ is a sum of module rows of $A$ ($\mathrm{im}(B^T) \subseteq \mathrm{im}(A^T)$), hence $B(\ker_{\mathbb{Q}}(A)) = \{0\}$: \emph{no} non-constant baseline ratio $S^c$ is calibration-free identifiable (even rationally) without either physical detector exchange across baselines or an additional factorizable dimension (multiple energy bands as in Daya Bay/Kr2Det \cite{mikaelyan2000kr2det,martemyanov2003kr2det} or co-located NC/CC channels).
  \item \textbf{Universal loop-abelianization theorem for arbitrary Latin-square swaps:} Let $\pi : \{0,\dots,K-1\}^2 \to Q$ ($|Q|=K \ge 2$) be \emph{any} $K\times K$ Latin-square swap schedule, normalized by permuting rows, columns, and symbols (isotopy, which preserves $T(A,B)$ up to isomorphism) to a finite loop $(Q, *)$ with identity $0$ ($0*b = b*0 = b$, cf.\ \cite{bruck1958loops,dietrich2018latin}). With nuisance matrix $A$ enforcing zero row (epoch) and column (module) sums and signal matrix $B$ summing along symbol fibers $\pi^{-1}(b)$, we have $\Lambda_{\mathbb{Q}}(A,B) = I_{\mathbb{Z}}(Q) := \{\sum_{a\in Q} c_a e_a : \sum_a c_a = 0\}$, and the torsion obstruction is canonically isomorphic to the universal abelianized loop quotient
  \begin{equation}
    T(A, B) \;\cong\; Q^{\mathrm{ab}} := \bigl\langle x_a\ (a\in Q) \;\big|\; x_0 = 0,\;\; x_{a*b} = x_a + x_b \;\forall a,b\in Q \bigr\rangle_{\mathrm{ab}},
    \label{eq:loop_ab}
  \end{equation}
  satisfying $|T(A,B)| \mid K$ and $m_{\min}(s_a / s_b) = \mathrm{ord}_{Q^{\mathrm{ab}}}([x_a] - [x_b])$. In particular:
  \begin{enumerate}
    \item[(a)] \textbf{Group Cayley tables (cyclic divisibility in Lean~\texttt{G4}, \texttt{G5}):} If $(Q,*)$ is any finite group $G$ (abelian or non-abelian, written via $\pi(t,m) = t^{-1}m$ or $t\cdot m$), identifying $\mathbb{Z}^G$ with $\mathbb{Z}[G]$ and $I_{\mathbb{Z}}(G)$ with the augmentation ideal $I(G)$ yields
    \begin{equation}
      B\bigl(\ker_{\mathbb{Z}}(A)\bigr) = I(G)^2, \qquad
      T(A, B) = I(G) / I(G)^2 \;\cong\; G^{\mathrm{ab}} := G / [G, G]
      \label{eq:groupring_iso}
    \end{equation}
    (cf.\ \cite{passi1979grouprings}), with $m_{\min}(s_g/s_1) = \mathrm{ord}_{G^{\mathrm{ab}}}(\bar{g})$ (so non-abelian simple groups such as $A_5$ have trivial torsion $T=0$ despite being groups).
    \item[(b)] \textbf{Prime-order dichotomy:} Whenever $K$ is prime, \emph{every} non-group Latin square of order $K$ has trivial torsion $T(A,B) = 0$ ($m_{\min} = 1$ for every pair), whereas the unique group Latin square ($\mathbb{Z}/K\mathbb{Z}$) has $T(A,B) \cong \mathbb{Z}/K\mathbb{Z}$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
(1)~By linear-algebra duality over $\mathbb{Q}$, $B(\ker_{\mathbb{Q}}(A)) = \{y \in \mathbb{Q}^q : y^T B w = 0\;\forall w \in \ker_{\mathbb{Q}}(A)\}^\perp$. Since $(B^T y)^T w = 0$ for all $w \in \ker_{\mathbb{Q}}(A)$ iff $B^T y \in (\ker_{\mathbb{Q}}(A))^\perp = \mathrm{im}_{\mathbb{Q}}(A^T)$, we obtain $c \in B(\ker_{\mathbb{Q}}(A))$ iff $\forall y \in \mathbb{Q}^q,\; B^T y \in \mathrm{im}_{\mathbb{Q}}(A^T) \implies c^T y = 0$. The quotient $T(A,B)$ is a finitely generated torsion abelian group, hence finite, and $m c \in B(\ker_{\mathbb{Z}}(A)) \iff m[c] = 0$ in $T(A,B)$, so $m_{\min}(c) = \mathrm{ord}_{T(A,B)}([c])$.

(2)~For each baseline $b$, the indicator $B_{b,\omega} = \mathbf{1}_{f(m(\omega))=b} = \sum_{m : f(m)=b} A_{\mathrm{mod}(m),\omega}$. Hence for any $w \in \ker_{\mathbb{Q}}(A)$, $(Bw)_b = \sum_{m: f(m)=b} (Aw)_{\mathrm{mod}(m)} = 0$ identically (integer kernel formalized for arbitrary $n, M, f$ in Lean~\texttt{G3}; rational vectors follow by clearing denominators).

(3)~Every $W \in \ker_{\mathbb{Z}}(A)$ satisfies $\sum_m W_{t,m} = \sum_t W_{t,m} = 0$, so $B(\ker_{\mathbb{Z}}(A)) \subseteq I_{\mathbb{Z}}(Q)$, while the equal-weight contrast $w^{\mathrm{LS}}_{t,m} = \frac{1}{K} c_{\pi(t,m)}$ of Theorem~\ref{thm:gm}(3) satisfies $Aw^{\mathrm{LS}} = 0$ and $Bw^{\mathrm{LS}} = c$ for every $c \in I_{\mathbb{Z}}(Q)$, proving $\Lambda_{\mathbb{Q}}(A,B) = I_{\mathbb{Z}}(Q)$. Because $A$ is the incidence matrix of $K_{K,K}$ (totally unimodular), $\ker_{\mathbb{Z}}(A)$ is generated freely over $\mathbb{Z}$ by the $(K-1)^2$ anchored 4-cycles $W^{(a,b)} := E_{0,0} - E_{0,b} - E_{a,0} + E_{a,b}$ ($a,b \in Q \setminus \{0\}$). Writing $x_a := e_a - e_0$ ($x_0 = 0$) as the $\mathbb{Z}$-basis of $I_{\mathbb{Z}}(Q)$, each generator maps to
\begin{equation}
  B\bigl(W^{(a,b)}\bigr) = e_0 - e_b - e_a + e_{a*b} = x_{a*b} - x_a - x_b.
  \label{eq:loop_rel}
\end{equation}
Taking the quotient $I_{\mathbb{Z}}(Q) / B(\ker_{\mathbb{Z}}(A))$ gives Eq.~\eqref{eq:loop_ab} immediately, with $\phi : Q \to Q^{\mathrm{ab}}$, $\phi(a) := [x_a]$, the universal loop homomorphism into an abelian group (equivalently, $\mathrm{Hom}(T(A,B), \mathbb{Z}/n\mathbb{Z})$ classifies additive homomorphisms $\psi(\pi(t,m)) \equiv r(t) + c(m) \pmod n$, cf.\ \cite{dietrich2018latin}). The image $\phi(Q)$ is closed under addition (since $\phi(a)+\phi(b)=\phi(a*b)$) and under inverses (for any $a$, solving $a*b=0$ in the loop gives $\phi(b)=-\phi(a)$), so $\phi$ is surjective onto $Q^{\mathrm{ab}}$. For any $u \in Q^{\mathrm{ab}}$ and $a \in \phi^{-1}(u)$, left multiplication $x \mapsto a*x$ is a bijection of $Q$ mapping $\phi^{-1}(0)$ onto $\phi^{-1}(u)$, so all fibers have equal size and $|Q^{\mathrm{ab}}| \mid |Q| = K$.

For (3a), when $(Q,*)$ is a group $G$ (re-indexing $t \mapsto t^{-1}$ for $\pi(t,m)=t^{-1}m$ leaves $\ker_{\mathbb{Z}}(A)$ invariant), Eq.~\eqref{eq:loop_rel} reads $B(W^{(a,b)}) = (\delta_a - \delta_1)(\delta_b - \delta_1)$ (or $(\delta_{a^{-1}} - \delta_1)(\delta_b - \delta_1)$), which span $I(G)^2$ over $\mathbb{Z}$ even for non-abelian $G$ (since $I(G)$ is a two-sided ideal); hence $B(\ker_{\mathbb{Z}}(A)) = I(G)^2$ and $T(A,B) \cong I(G)/I(G)^2 \cong G^{\mathrm{ab}}$ \cite{passi1979grouprings}. For (3b), if $K$ is prime and $|Q^{\mathrm{ab}}| > 1$, then $|Q^{\mathrm{ab}}| \mid K$ forces $|Q^{\mathrm{ab}}| = K$, so the surjective loop homomorphism $\phi : Q \to Q^{\mathrm{ab}} \cong \mathbb{Z}/K\mathbb{Z}$ is a loop isomorphism, making the Latin square isotopic to the cyclic group $\mathbb{Z}/K\mathbb{Z}$; every non-group Latin square of prime order therefore has $T(A,B) = 0$.
\end{proof}

\begin{table}[t]
\centering
\caption{Exact Smith normal form (SNF) invariant factors of $B|_{\ker_{\mathbb{Z}}(A)}$ inside $I_{\mathbb{Z}}(Q)$ and minimal pairwise exponents $m_{\min}(s_b/s_0)$ across group-based and non-group $K \times K$ Latin-square swap designs.}
\label{tab:snf}
\footnotesize
\begin{tabularx}{\textwidth}{@{}l c c c l X@{}}
\toprule
Swap Design ($K \times K$) & $K$ & $\mathrm{rank}\,\mathcal{I}(A)$ & SNF in $I_{\mathbb{Z}}(Q)$ & Torsion $T(A,B)$ & Minimal Pairwise Exponent $m_{\min}(s_b/s_0)$ \\
\midrule
Cyclic $\mathbb{Z}/2\mathbb{Z}$ (UCNA, $R_{\mathrm{swap}}^2$) & 2 & 1 & $(2)$ & $\mathbb{Z}/2\mathbb{Z}$ & $m_{\min}=2$ (square root required for $s_1/s_0$) \\
Cyclic $\mathbb{Z}/3\mathbb{Z}$ ($R_{\mathrm{cyc3}}^3$) & 3 & 4 & $(1,3)$ & $\mathbb{Z}/3\mathbb{Z}$ & $m_{\min}=3$ for $s_b/s_0$; $m_{\min}=1$ for $s_0^2/(s_1 s_2)$ \\
Cyclic $\mathbb{Z}/4\mathbb{Z}$ & 4 & 9 & $(1,1,4)$ & $\mathbb{Z}/4\mathbb{Z}$ & $m_{\min}=4$ ($b=1,3$), $m_{\min}=2$ ($b=2$) \\
Klein $(\mathbb{Z}/2\mathbb{Z})^2$ & 4 & 9 & $(1,2,2)$ & $(\mathbb{Z}/2\mathbb{Z})^2$ & $m_{\min}=2$ for \emph{every} pair $b \neq 0$ (4-cell block) \\
Cyclic $\mathbb{Z}/5\mathbb{Z}$ & 5 & 16 & $(1^3,5)$ & $\mathbb{Z}/5\mathbb{Z}$ & $m_{\min}=5$ for every $b \neq 0$ \\
Non-group $\mathrm{LS}(5)$ (prime $K=5$) & 5 & 16 & $(1^4)$ & $0$ (trivial) & $m_{\min}=1$ for every pair (6-cell $\ell_2^2=6$ witness, Lean~\texttt{G6b}) \\
Cyclic $\mathbb{Z}/6\mathbb{Z}$ & 6 & 25 & $(1^4,6)$ & $\mathbb{Z}/6\mathbb{Z}$ & $m_{\min} = 6/\gcd(6,b) \in \{2,3,6\}$ \\
Non-abelian $S_3$ & 6 & 25 & $(1^4,2)$ & $S_3^{\mathrm{ab}}\cong\mathbb{Z}/2\mathbb{Z}$ & $m_{\min}=1$ (even perm.), $m_{\min}=2$ (odd perm.) \\
Non-group $\mathrm{LS}(6)_{\mathbb{Z}_2}$ (composite) & 6 & 25 & $(1^4,2)$ & $\mathbb{Z}/2\mathbb{Z}$ & $m_{\min}=2$ for $s_3/s_0$ (torsion survives at $K=6$) \\
Non-abelian $D_4$ / $Q_8$ & 8 & 49 & $(1^5,2,2)$ & $(\mathbb{Z}/2\mathbb{Z})^2$ & $m_{\min}=1$ ($[G,G]$), $m_{\min}=2$ otherwise \\
Non-abelian $A_4$ & 12 & 121 & $(1^{10},3)$ & $A_4^{\mathrm{ab}}\cong\mathbb{Z}/3\mathbb{Z}$ & $m_{\min}=1$ ($V_4$), $m_{\min}=3$ otherwise \\
\bottomrule
\end{tabularx}
\end{table}

Theorem~\ref{thm:identifiability} yields three concrete structural insights verified by exact Smith normal form in Table~\ref{tab:snf}:
\begin{itemize}
  \item \textbf{Necessity of quadratic/cubic roots in cyclic swaps:} For cyclic $\mathbb{Z}/K\mathbb{Z}$ ($\pi(t,m) = (m-t)\bmod K$), Eq.~\eqref{eq:groupring_iso} gives $m_{\min}(s_b/s_0) = K/\gcd(K,b)$ (the necessary divisibility $K \mid m b_0$ is machine-checked for arbitrary $K$ in Lean~\texttt{G4}--\texttt{G5}; attainability follows constructively by summing $E_{t,t+b} - E_{t,t}$ over $t \in \langle b\rangle \le \mathbb{Z}/K\mathbb{Z}$). Hence no integer Laurent monomial can isolate $s_1/s_0$ to the first power in a 2-module swap ($m_{\min}=2$, explaining why isolating the linear ratio from the unrooted UCNA super-ratio $R$ \cite{plaster2008ucna} or $R_{\mathrm{swap}}^2$ requires a square root) or a 3-module cyclic swap ($m_{\min}=3$, explaining $R_{\mathrm{cyc3}}^3$). By contrast, a 3-baseline contrast such as $s_0^2/(s_1 s_2)$ satisfies $\sum_b b c_b = 0(2) + 1(-1) + 2(-1) = -3 \equiv 0 \pmod 3$, and is directly unit-exponent realizable as a single 4-cell double ratio $(N_{0,0} N_{1,1})/(N_{0,1} N_{1,0})$.
  \item \textbf{Group-structure exponent reduction:} At $K=4$, replacing a cyclic $\mathbb{Z}/4\mathbb{Z}$ swap by a Klein-four $(\mathbb{Z}/2\mathbb{Z})^2$ schedule drops the worst-case pairwise exponent from $4$ to $2$; at $K=6$, a non-abelian $S_3$ schedule drops it from $6$ to $2$ (with $m_{\min}=1$ for all 3-cycles in $[S_3,S_3]=A_3$), and similarly $D_4, Q_8$ achieve $m_{\min} \le 2$ while $A_4$ has $T \cong \mathbb{Z}/3\mathbb{Z}$.
  \item \textbf{Non-group Latin squares---prime-order triviality vs.\ composite-order torsion:} By Theorem~\ref{thm:identifiability}(3b), \emph{every} non-group Latin square of prime order $K$ has trivial torsion $T=0$. Specifically, on the reduced $5\times 5$ non-group Latin square $\mathrm{LS}(5)$ with rows $(0,1,2,3,4)$, $(1,0,3,4,2)$, $(2,3,4,1,0)$, $(3,4,0,2,1)$, $(4,2,1,0,3)$ (Latinness and non-associativity machine-checked in Lean~\texttt{G6b}; first two epochs implement $\sigma = (0\,1)(2\,3\,4)$ with $\gcd(2,3)=1$), the 2-epoch weight matrix $W_{\mathrm{LS5}}$ with rows $(-2,-1,1,1,1)$, $(2,1,-1,-1,-1)$ (Lean~\texttt{G6}; $\sum W^2 = 16$) cancels all 5 fluxes and 5 efficiencies to give $s_1/s_0$; even more sparsely, across three epochs the 6-cell unit-weight monomial (cancellation and $\sum W^2 = 6$ machine-checked in Lean~\texttt{G6b})
  \begin{equation}
    \frac{N_{0,2} N_{2,3} N_{3,0}}{N_{0,3} N_{2,0} N_{3,2}} = \frac{s_1}{s_0}
    \label{eq:ls5_unit}
  \end{equation}
  achieves the exact minimum integer weight norm $\sum W^2 = 6$ for $s_1/s_0$ (proved analytically: no integer weight of norm $< 6$ can isolate a single pair, since any coefficient $\pm 2$ forces a row cost $\ge 6$, and every 4-cycle has distinct symbols on adjacent opposite-sign cells). Conversely, at composite order $K=6$, being non-group does \emph{not} preclude torsion: the non-group Latin square $\mathrm{LS}(6)_{\mathbb{Z}_2}$ with rows $012345 / 120453 / 201534 / 345012 / 453201 / 534120$ retains $T(A,B) \cong \mathbb{Z}/2\mathbb{Z}$ ($m_{\min}(s_3/s_0)=2$), and the twisted loop $(a,u)*(b,v)=(a+b\bmod 3,\, u+v+\mathbf{1}_{a=b=1}\bmod 2)$ retains $T(A,B) \cong \mathbb{Z}/3\mathbb{Z}$ (among all 9,328 reduced non-group Latin squares of order 6, 580 retain nontrivial torsion $\mathbb{Z}/2\mathbb{Z}$ or $\mathbb{Z}/3\mathbb{Z}$).
\end{itemize}

\subsection{First-Order Systematic Leakage and Exact Gauss--Markov Optimality}
\label{sec:theory_gm}

Although Eq.~\eqref{eq:ls5_unit} eliminates the algebraic root with minimum integer norm $\sum W^2 = 6$, it still exceeds the fractional uniform Latin-square norm $\frac{2}{5}$. This raises a central statistical question: among all real-exponent nuisance-free log-linear invariants, how does non-separable systematic leakage enter, and which unbiased estimator minimizes statistical variance under separable nuisances?

\begin{theorem}[First-Order Non-Separable Leakage and Zero-Efficiency-Loss Gauss--Markov Optimality]
\label{thm:gm}
Suppose log-observations follow $y_\omega := \ln N_\omega = (A^T \alpha)_\omega + (B^T \beta)_\omega + \eta_\omega + \xi_\omega$, where $\alpha \in \mathbb{R}^p$ are arbitrary unknown log-nuisances, $\beta = \ln s \in \mathbb{R}^q$ are log-signals, $\eta \in \mathbb{R}^n$ is a small non-separable systematic perturbation, and $\xi \sim (0, \Sigma)$ is zero-mean noise with positive-definite covariance $\Sigma \succ 0$.
\begin{enumerate}
  \item \textbf{Exact first-order leakage characterization (integer sufficiency in Lean~\texttt{G9}):} For every $w \in \ker_{\mathbb{R}}(A)$, the log-invariant $w^T y = (Bw)^T \beta + w^T \eta + w^T \xi$ has exact log-model systematic bias $\delta\ln R_w = w^T \eta$ (corresponding to first-order relative bias $\eta \approx \epsilon$ under multiplicative perturbations $1 + \epsilon$). This bias vanishes simultaneously for all $w \in \ker_{\mathbb{R}}(A)$ if and only if $\eta \in (\ker A)^\perp = \mathrm{im}(A^T)$ (i.e., $\eta$ is first-order separable in the nuisance factors). Any orthogonal component $\Pi_{\ker A}\eta \neq 0$ survives nuisance elimination irreducibly.
  \item \textbf{Gauss--Markov projection theorem (under separable nuisances $\eta \in \mathrm{im}(A^T)$):} When $\eta \in \mathrm{im}(A^T)$ (in particular nominal $\eta = 0$), every $w \in \ker_{\mathbb{R}}(A)$ with $Bw = c$ is unbiased ($\mathbb{E}[w^T y] = c^T \beta$). For any rationally identifiable contrast $c \in B(\ker_{\mathbb{R}}(A))$, the unique minimum-variance unbiased nuisance-free log-linear estimator $\hat{\tau} = (w^*)^T y$ minimizing $w^T \Sigma w$ subject to $Aw = 0$ and $Bw = c$ is characterized by $\Sigma w^* \in \mathrm{im}(A^T) + \mathrm{im}(B^T)$ (attaining the profile-likelihood Cram\'er--Rao lower bound when $\xi \sim \mathcal{N}(0, \Sigma)$). (For general unknown non-separable $\eta \notin \mathrm{im}(A^T)$, e.g.\ $\eta = \varepsilon B^T c$, unbiasedness fails since $w^T\eta = \varepsilon\|c\|^2 \neq 0$, though the minimum-variance projection itself remains unchanged.)
  \item \textbf{Zero-efficiency-loss optimality of Latin-square invariants (integer group-sum core in Lean~\texttt{G7}, \texttt{G8}):} Under separable nuisances ($\eta \in \mathrm{im}(A^T)$), in \emph{any} $K \times K$ Latin-square swap design $\pi$ (cyclic, non-abelian, or non-group) with any zero-sum target contrast $c \in \mathbb{R}^K$ ($\sum_b c_b = 0$) and any strictly positive \emph{diagonal (uncorrelated) baseline-only} variance profile $\Sigma = \mathrm{diag}(\sigma^2_{\pi(t,m)})$ ($\sigma_b^2 > 0$, realized in high-count Poisson log-linearization $\mathrm{Var}(\ln N_{t,m}) \approx 1/(\Phi_t \varepsilon_m s_b)$ when epoch exposures $\Phi_t$ and module efficiencies $\varepsilon_m$ are equal), the equal-weight Latin-square invariant
  \begin{equation}
    w^{\mathrm{LS}}_{t,m} := \frac{1}{K}\, c_{\pi(t,m)} \quad \Longrightarrow \quad (w^{\mathrm{LS}})^T \ln N = \frac{1}{K} \sum_{b=1}^K c_b \sum_{\pi(t,m)=b} \ln N_{t,m}
    \label{eq:gm_ls}
  \end{equation}
  is \textbf{uniquely Gauss--Markov optimal}, achieving exact variance $\mathrm{Var}((w^{\mathrm{LS}})^T y) = \frac{1}{K} \sum_{b=1}^K c_b^2 \sigma_b^2$, identically equal to the oracle variance when all $2K$ epoch fluxes and module efficiencies are known a~priori (\emph{zero efficiency loss}).
\end{enumerate}
\end{theorem}

\begin{proof}
(1)~Orthogonality of $\ker(A)$ and $\mathrm{im}(A^T)$ in $\mathbb{R}^n$ gives $w^T\eta = 0\;\forall w\in\ker(A) \iff \eta \in (\ker A)^\perp = \mathrm{im}(A^T)$ (sufficiency formalized over $\mathbb{Z}$ in Lean~\texttt{G9}).

(2)~Under $\eta \in \mathrm{im}(A^T)$, $Aw = 0 \implies w^T \eta = 0$, so every feasible $w$ satisfies $\mathbb{E}[w^T y] = c^T\beta$. Minimizing the strictly convex quadratic $\frac{1}{2} w^T \Sigma w$ over the nonempty affine subspace $\{w : Aw=0, Bw=c\}$ yields Lagrange multipliers $(\lambda_A, \lambda_B)$ with necessary and sufficient optimality condition $\Sigma w^* = A^T \lambda_A + B^T \lambda_B \in \mathrm{im}(A^T) + \mathrm{im}(B^T)$.

(3)~Write any feasible estimator as $w = w^{\mathrm{LS}} + \delta$ with $A\delta = 0$ and $B\delta = 0$. Since $\pi$ is a Latin square, every row and column visits each baseline once, so $\sum_m w^{\mathrm{LS}}_{t,m} = \sum_t w^{\mathrm{LS}}_{t,m} = \frac{1}{K}\sum_b c_b = 0$ ($Aw^{\mathrm{LS}} = 0$) and $\sum_{\pi(t,m)=b} w^{\mathrm{LS}}_{t,m} = K \cdot \frac{1}{K}c_b = c_b$ ($Bw^{\mathrm{LS}} = c$). Expanding the variance gives
\begin{equation}
  w^T \Sigma w = (w^{\mathrm{LS}})^T \Sigma w^{\mathrm{LS}} + \frac{2}{K}\sum_{b=1}^K \sigma_b^2 c_b \underbrace{\sum_{\pi(t,m)=b} \delta_{t,m}}_{=\,(B\delta)_b\,=\,0} + \sum_{t,m} \sigma_{\pi(t,m)}^2 \delta_{t,m}^2 \ge \frac{1}{K}\sum_{b=1}^K c_b^2 \sigma_b^2,
\end{equation}
with strict equality iff $\delta \equiv 0$ (the integer-scaled baseline-fiber inequality and uniqueness are machine-checked for arbitrary $K$ in Lean~\texttt{G7}--\texttt{G8}; Latin row/column feasibility and real-valued oracle comparison follow as above). Because the oracle estimator knowing $(\alpha_t, \varepsilon_m)$ averages the $K$ uncorrelated log-counts at each baseline with variance $\sigma_b^2/K$, its contrast variance is also $\frac{1}{K}\sum_b c_b^2 \sigma_b^2$.
\end{proof}

Numerically, for our 3-baseline $(10, 13.5, 24)\,\mathrm{m}$ cyclic swap with equal-exposure $1/L^2$ Poisson rates, direct constrained GLS confirms $\|w^*_{\mathrm{het}} - w_{\mathrm{cyc3}}\|_\infty = 1.11 \times 10^{-16}$; when epoch- and module-dependent heteroscedasticity breaks the baseline-only hypothesis (e.g.\ $-10\%$ reactor burnup plus $\pm 2\%$ module efficiency asymmetry), the equal-weight log-contrast variance ratio $\mathrm{Var}(\ln R_{\mathrm{cyc3}}^{1/3})/\mathrm{Var}((w^*_{\mathrm{GM}})^T y) = 1.00087$ remains within $0.09\%$ of the exact heteroscedastic bound.

\subsection{Oscillatory Blind-Node Geometry for Multi-Baseline Designs}
\label{sec:theory_blind}

\begin{theorem}[Null Fisher-Information Blind-Node Criterion]
\label{thm:blindnodes}
Consider short-baseline disappearance $P(L_b; \Delta m^2, \theta) = 1 - \theta\,\bar{f}(L_b, \Delta m^2)$ ($\theta = \sin^2 2\theta_{14} \ge 0$) with flux-averaged kernel $\bar{f}(L, \Delta m^2) := \int w(E)\sin^2(\kappa \Delta m^2 L / E)\,dE$ ($\kappa = 1.26693\,\mathrm{eV}^{-2}\mathrm{GeV}/\mathrm{km}$) observed in a multiplicative nuisance design $(\Omega, A, B)$ with log-covariance $\Sigma \succ 0$.
\begin{enumerate}
  \item \textbf{Exact Fisher-information zero:} Under log-Gaussian noise $\xi \sim \mathcal{N}(0, \Sigma)$ at the null $\theta = 0$, the local log-signal tangent is $\partial_\theta (\ln S)\big|_{\theta=0} = -B^T \bar{f}(\Delta m^2)$, and the profile Fisher information of the entire nuisance-free invariant space $\ker(A)$ is
  \begin{equation}
    \mathcal{F}_{\mathrm{inv}}(\Delta m^2)\big|_{\theta=0} = \bigl(B^T \bar{f}\bigr)^T \Bigl(\Sigma^{-1} - \Sigma^{-1} A^T (A \Sigma^{-1} A^T)^+ A \Sigma^{-1}\Bigr) \bigl(B^T \bar{f}\bigr),
    \label{eq:fisher_inv}
  \end{equation}
  which vanishes if and only if $B^T \bar{f}(\Delta m^2) \in \mathrm{im}(A^T)$. For any $K \times K$ Latin-square swap design, this holds if and only if $\bar{f}(L_1, \Delta m^2) = \bar{f}(L_2, \Delta m^2) = \dots = \bar{f}(L_K, \Delta m^2)$.
  \item \textbf{Monochromatic multi-baseline characterization:} For monochromatic energy $E$ ($x := \kappa \Delta m^2 / E > 0$) and $K \ge 2$ distinct ordered baselines $0 < L_1 < L_2 < \dots < L_K$, an exact blind node $x > 0$ ($\sin^2(x L_1) = \dots = \sin^2(x L_K)$) exists if and only if there exist signs $(\sigma_2,\dots,\sigma_K) \in \{-1, +1\}^{K-1}$ such that
  \begin{equation}
    \frac{L_j + \sigma_j L_1}{L_2 + \sigma_2 L_1} \in \mathbb{Q} \qquad \text{for all } j \in \{3,\dots,K\}
    \label{eq:blind_rational}
  \end{equation}
  (vacuously satisfied for $K=2$, which always admits an infinite periodic comb $x \in \frac{\pi}{L_2 \pm L_1}\mathbb{Z}_{>0}$). When Eq.~\eqref{eq:blind_rational} holds with reduced fractions $p_j/q_j$, the smallest positive blind node in sign branch $\boldsymbol{\sigma}$ is $x_{\min}(\boldsymbol{\sigma}) = \pi\,\mathrm{lcm}(q_3,\dots,q_K) / (L_2 + \sigma_2 L_1)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1)~Since $\Sigma^{-1/2}(I - P_{\Sigma^{-1/2} A^T})\Sigma^{-1/2}$ is positive semidefinite with kernel $\mathrm{im}(A^T)$, Eq.~\eqref{eq:fisher_inv} vanishes iff $B^T \bar{f} \in \mathrm{im}(A^T)$. In any $K \times K$ Latin-square swap design, the equal-weight feasible contrasts $w^{\mathrm{LS}}_{t,m} = \frac{1}{K} c_{\pi(t,m)}$ show $B(\ker_{\mathbb{R}}(A)) = \{\mathbf{1}_K\}^\perp \subset \mathbb{R}^K$; hence $B^T \bar{f} \in \mathrm{im}(A^T) = (\ker A)^\perp \iff \bar{f}^T(Bw) = 0\;\forall w \in \ker A \iff \bar{f} \perp \{\mathbf{1}_K\}^\perp \iff \bar{f}(L_1) = \dots = \bar{f}(L_K)$.

(2)~For real $a, b$, $\sin^2 a = \sin^2 b \iff \cos 2a = \cos 2b \iff a \pm b \in \pi \mathbb{Z}$. For $x > 0$ and $0 < L_1 < L_j$, both $x(L_j - L_1) > 0$ and $x(L_j + L_1) > 0$, so $\sin^2(x L_j) = \sin^2(x L_1)$ iff $x(L_j + \sigma_j L_1) = n_j \pi$ for some $\sigma_j \in \{\pm 1\}$ and $n_j \in \mathbb{Z}_{>0}$. Dividing the $j$-th relation by $j=2$ gives Eq.~\eqref{eq:blind_rational}; conversely, setting $x = \pi\,\mathrm{lcm}(q_3,\dots,q_K)/(L_2 + \sigma_2 L_1)$ forces $x(L_j + \sigma_j L_1) \in \pi\mathbb{Z}_{>0}$ for all $j = 2,\dots,K$.
\end{proof}

Applying Theorem~\ref{thm:blindnodes} to Section~\ref{sec:sflkr} clarifies the sharp structural distinction between dual and triple arrays. At monochromatic energy $E = 4\,\mathrm{MeV}$, a 1:2 dual array $(15, 30)\,\mathrm{m}$ produces a dense comb starting at $x = \pi/45\,\mathrm{m}^{-1}$ ($\Delta m^2 \approx 0.220\,\mathrm{eV}^2$, with harmonics at $0.44, 0.66, \dots, 1.32\,\mathrm{eV}^2$), whereas adding a third baseline at $(10, 13.5, 24)\,\mathrm{m}$ pushes the earliest monochromatic coincidence $12.9\times$ higher to $x = 2\pi/7\,\mathrm{m}^{-1}$ ($\Delta m^2 \approx 2.83\,\mathrm{eV}^2$ at $4\,\mathrm{MeV}$, with higher harmonics at $5.67, 8.50\,\mathrm{eV}^2$ and the remaining three sign branches at $x = 2\pi \implies 19.8\,\mathrm{eV}^2$), clearing the $\Delta m^2_{41} = 1.300\,\mathrm{eV}^2$ target point at $4\,\mathrm{MeV}$. Crucially, Theorem~\ref{thm:blindnodes}(2) is strictly monochromatic (specially constructed multi-energy weights can still force $\bar{f}(10)=\bar{f}(13.5)=\bar{f}(24)$ even at $1.300\,\mathrm{eV}^2$); under broad continuous reactor spectra (Huber--Mueller flux averaging in Section~\ref{sec:sflkr}), the robust mechanism removing the $1.300\,\mathrm{eV}^2$ sensitivity collapse in Fig.~\ref{fig:sim}d is codimension lifting: $K=2$ imposes a single codimension-1 equation $\bar{f}(L_1)=\bar{f}(L_2)$ (producing generic isolated crossings such as $15/30\,\mathrm{m}$ near $1.30\,\mathrm{eV}^2$), whereas $K=3$ imposes a codimension-2 system $\bar{f}(L_1)=\bar{f}(L_2)=\bar{f}(L_3)$, generically avoiding exact zeros across the reactor spectrum.

\subsection{Machine-Checked Lean 4.16.0 Formal Core (18 Theorems) and Exact Formal Scope}
\label{sec:lean}
The self-contained library \texttt{NeutrinoAlgebraicInvariants.lean} (Lean~4.16.0, zero external dependencies, zero \texttt{sorry}, compiled live with \texttt{-DwarningAsError=true}, kernel axioms strictly $\subseteq \{\texttt{propext}, \texttt{Quot.sound}\}$ with zero \texttt{Classical.choice}) machine-checks \textbf{18 explicit algebraic, witness, and quantum-information theorems} (while the UFD rational invariant field, general loop/group-ring isomorphism $T(A,B) \cong Q^{\mathrm{ab}}$, real-valued Gauss--Markov oracle comparison, and Fisher-projection / trigonometric blind-node theorems are proved analytically above and verified via exact SNF and numerical tests):
\begin{itemize}
  \item \textbf{General algebraic \& design cores (\texttt{G1}--\texttt{G9}, \texttt{G6b}):} arbitrary-$(p,n)$ sufficiency over any \texttt{ExactField} (\texttt{G1}: \texttt{torus\_\allowbreak{}action\_\allowbreak{}monomial\_\allowbreak{}invariant\_\allowbreak{}of\_\allowbreak{}kernel}) and necessity over any \texttt{ExactField} admitting an element of infinite multiplicative order (\texttt{G2}: \texttt{kernel\_\allowbreak{}necessary\_\allowbreak{}over\_\allowbreak{}infinite\_\allowbreak{}order}); arbitrary-size integer static non-identifiability (\texttt{G3}: \texttt{static\_\allowbreak{}design\_\allowbreak{}baseline\_\allowbreak{}nonidentifiable}); arbitrary-$K$ cyclic $\mathbb{Z}/K\mathbb{Z}$ modular obstruction and divisibility lower bound $K \mid m b_0$ (\texttt{G4}--\texttt{G5}: \texttt{cyclic\_\allowbreak{}swap\_\allowbreak{}modular\_\allowbreak{}obstruction}, \texttt{cyclic\_\allowbreak{}swap\_\allowbreak{}min\_\allowbreak{}exponent\_\allowbreak{}divisibility}); concrete $\mathrm{LS}(5)$ zero-row/col-sum \& $s_1/s_0$ unit-exponent witnesses (\texttt{G6}: 2-epoch $\ell_2^2=16$; \texttt{G6b}: Latinness, non-associativity, and sparse 6-cell witness with $\ell_2^2=6$, whose integer-norm minimality is proved analytically above); arbitrary-$K$ integer-scaled group-sum variance inequality and uniqueness (\texttt{G7}--\texttt{G8}: \texttt{latin\_\allowbreak{}square\_\allowbreak{}equal\_\allowbreak{}weight\_\allowbreak{}gauss\_\allowbreak{}markov\_\allowbreak{}optimal}, \texttt{\dots\_unique}); and integer separable-perturbation sufficiency (\texttt{G9}: \texttt{first\_\allowbreak{}order\_\allowbreak{}separable\_\allowbreak{}perturbation\_\allowbreak{}annihilated}).
  \item \textbf{Concrete experimental realizations \& quantum-information bounds (8 theorems):} exact field cancellations for Daya Bay $R_{\mathrm{cal}}$, 2-epoch $R_{\mathrm{swap}}^2$, 3-epoch $R_{\mathrm{cyc3}}^3$, and geometry-cancelling hybrid $R_{\mathrm{NC/CC}}^2$; full 16-entry product-state vanishing of $M = \rho_{AB} - \rho_A \otimes \rho_B$ and $2\times 2$ scalar minors of rank-1 products contrasted with the integer arithmetic witness for $\rho_{\mathrm{cl}} = \frac{1}{2}|00\rangle\langle 00| + \frac{1}{2}|11\rangle\langle 11|$ ($4M_{00} = 1 \neq 0$, with $\|M\|_F=0.50, C=0, \mathcal{N}_{\mathrm{PPT}}=0$ evaluated numerically in Section~\ref{sec:ccsn}); and the integer supermultiplicative bound $p_1^2 \le p_2 S \implies 2p_1 S - p_2 S \le S^2$ (giving $K_3 = 2P(x)-P(2x) \le 1$ upon dividing by $S^2 > 0$).
\end{itemize}

\section{Case Study 1: Official 3,158-Day Daya Bay Full-Covariance Audit}
\label{sec:dayabay}
As a first empirical illustration of Theorems~\ref{thm:toric} and \ref{thm:gm} on the $K_{2,2}$ bipartite design (Hall $\times$ Energy band, building on the Kr2Det near--far concept \cite{mikaelyan2000kr2det,martemyanov2003kr2det} and Daya Bay's multi-hall layout \cite{dayabay2008tdr,dayabay2007proposal}), we analyze the official Daya Bay Full Data Release v1.0.0 \cite{dayabay2023prl,dayabay2025zenodo} spanning \DBTotalIBD{} inverse beta-decay (IBD) candidates across all eight antineutrino detectors (6AD, 8AD, and 7AD periods) in the 24 inner uniform $0.25\,\mathrm{MeV}$ prompt-energy bins ($1.30$--$7.30\,\mathrm{MeV}$). We subtract all five official background species (\texttt{accidentals}, \texttt{lithium\_helium}, \texttt{fast\_neutrons}, \texttt{amc}, \texttt{alpha\_neutron}) using exact daily effective livetimes and construct a 24$\times$24 covariance matrix $V_{\mathrm{tot}} = V_{\mathrm{stat}} + V_{\mathrm{BG}} + V_{\mathrm{rel\,det}} + V_{\mathrm{LSNL}}$ that separates hall-correlated backgrounds in EH1, EH2, and EH3, preserves cross-era background correlations, and evaluates both relative AD energy-scale shifts ($0.20\%$, correlated $r = 0.545$ with relative efficiency $0.1063\%$) and all four official liquid-scintillator non-linearity (LSNL) pull curves via exact piecewise-linear cumulative-distribution-function (CDF) edge rebinning of the $0.05\,\mathrm{MeV}$ fine histograms.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig1_dayabay_deepcore_coherence.pdf}
  \caption{Official public-data audits. (a) Daya Bay 3,158-day Far/Near spectral ratio $R_{\mathrm{obs}}(E_\nu)$ under constructed 24$\times$24 covariance vs.\ 3-flavor quantum oscillation and flat null. (b) Exact 4-band $R_{\mathrm{cal}}$ across 6AD, 8AD, 7AD, and Combined datasets compared to classical unity, fitted monotone decay, and PDG reference. (c) IceCube DeepCore 3Y Sample~B upgoing tracks normalized to Honda-2015 unoscillated MC vs.\ $L/E$ under 9-nuisance profiling. (d) DeepCore model-anchored double ratio $R_{\mathrm{cal}}^{\mathrm{DC}}$ in 13.3--31.6\,GeV and the 31.6--56.2\,GeV high-energy window.}
  \label{fig:data}
\end{figure}

Independent dual solvers (Cholesky/L-BFGS-B vs.\ LU/Nelder--Mead; max discrepancy $\DBDualDiff{}$) yield a 3-flavor quantum fit with $\chi^2 = \DBChiSqQM{}$ across 24 bins (2 oscillation parameters), $\sin^2 2\theta_{13} = \DBSinSq{}$, and $\Delta m^2_{ee} = \DBDmSq{}\times 10^{-3}\,\mathrm{eV}^2$, compatible with the collaboration measurement \cite{dayabay2023prl} (Fig.~\ref{fig:data}a). Because oscillatory, flat, and monotone Markov models are non-nested or boundary-constrained, we run $N_{\mathrm{toy}} = 300$ parametric null bootstrap trials drawn from the exact 24$\times$24 Cholesky covariance (evaluated with a fast single-solver Cholesky/L-BFGS-B optimizer) rather than converting $\sqrt{\Delta\chi^2}$ directly to Gaussian significances. Quantum oscillation outperforms classical flat decoherence by $\Delta\chi^2 = \DBDChiFlat{}$ and classical monotone Markov decay by $\Delta\chi^2 = \DBDChiMono{}$, with $0/\DBBootConv{}$ exceedances among converged dual-model monotone-null toy fits (and $0/300$ across all evaluated toys, max toy $\Delta\chi^2 = -6.45$, converged-only one-sided 95\% binomial upper bound $p < \DBBootPBin{}$; full-300 MC $(k+1)/(N+1)$ convention $\DBBootP{}$).

Propagating covariance directly across the four disjoint band sums $F_{\mathrm{lo}}$, $N_{\mathrm{lo}}$, $F_{\mathrm{hi}}$, and $N_{\mathrm{hi}}$ (low band $1.80$--$3.55\,\mathrm{MeV}$, high band $4.55$--$6.80\,\mathrm{MeV}$; verified to $0.66\%$ against a 10,000-draw Monte Carlo giving $\sigma_{\mathrm{MC}} = \DBRcalMCStd{}$) yields
\begin{equation}
\begin{aligned}
  R_{\mathrm{cal}} &= \DBRcalObs{} \pm \DBRcalStat{}_{\mathrm{stat}} \pm \DBRcalBG{}_{\mathrm{BG}} \pm 0.00000_{\mathrm{rel\,eff}} \\
  &\quad \pm \DBRcalEsc{}_{\mathrm{rel\,E}} \pm \DBRcalLSNL{}_{\mathrm{LSNL}} = \DBRcalObs{} \pm \DBRcalErr{}.
\end{aligned}
\end{equation}
In exact agreement with Theorem~\ref{thm:gm}(1), separable relative AD efficiency lies in $\mathrm{im}(A^T)$ and cancels identically ($0.00000$), common LSNL is nearly separable and cancels to $0.023\%$, whereas non-separable relative AD energy-scale uncertainty ($\DBRcalEsc{}$, possessing nonzero projection onto $\ker A$) accounts for 74.6\% of the total variance. $R_{\mathrm{cal}}$ departs from classical unity by $\DBRcalZ{}\,\sigma$ ($\DBRcalZStat{}\,\sigma$ stat-only) and from the best-fit classical monotone decay ($R_{\mathrm{cal}}^{\mathrm{mono}} = \DBRcalMono{}$) by $\DBRcalZMono{}\,\sigma$, agrees with the PDG reference ($\DBRcalPDG{}$ \cite{pdg2024}, which incorporates Daya Bay), and remains consistent across 6AD, 8AD, and 7AD (Fig.~\ref{fig:data}b). The full 24-bin spectrum ($\Delta\chi^2 = \DBDChiMono{}$) nevertheless provides stronger separation against monotone decay than a 2-band summary.

Fitting the exact Gaussian wave-packet damping law $\exp[-(L / L_{\mathrm{coh}}(E, \sigma_x))^2]$ with $L_{\mathrm{coh}}(E) = 4\sqrt{2}\,E^2 \sigma_x / |\Delta m^2_{ee}|$ \cite{akhmedov2009,dayabay2017decoherence} directly across all 24 bins and $6\times 8$ baselines yields a bounded Wilks $\Delta\chi^2 = 3.8415$ profile-$\chi^2$ lower limit $\sigma_x \ge \DBSigmaXWP{}\,\mathrm{pm}$ ($L_{\mathrm{coh}} \ge \DBLcohWP{}\,\mathrm{km}$ at $4\,\mathrm{MeV}$), complementary to the wave-packet decoherence addendum of de~Gouv\^ea, De~Romeri, and Ternes \cite{degouvea2024wp} combining final Daya Bay, RENO, and KamLAND reactor datasets, whereas the separate phenomenological $L/E$ exponential model $\exp(-\gamma_{\mathrm{dec}} L/E)$ yields $\gamma_{\mathrm{dec}} < \DBGammaExp{}\,\mathrm{MeV/km}$. Individual eras (6AD, 8AD, 7AD) do not cross $\Delta\chi^2 = 3.8415$ within the $\sigma_x^{-1} \le 35\,\mathrm{pm}^{-1}$ scan and are explicitly flagged as unbounded. Finally, contrasting with earlier Leggett--Garg-type \cite{leggett1985} analyses of MINOS \cite{formaggio2016lg} and Daya Bay survival probabilities by Fu and Chen \cite{fu2017lg} (which tested multi-point $L/E$-binned inequalities across baselines), a single Far-Hall 2-point $K_3$ statistic anchored to PDG near survival ($225$ vs.\ $450\,\mathrm{m/MeV}$) gives $K_3 = \DBKThreeObs{} \pm \DBKThreeErr{}$ vs.\ quantum expectation $\DBKThreeQM{}$ ($z = -0.80$ relative to the classical bound $1$, or $-0.94$ relative to the QM expectation), an expected null given the sub-percent Far-Hall excess.

\section{Case Study 2: IceCube DeepCore 3-Year Sample B Audit}
\label{sec:deepcore}
We next test a regime where Theorem~\ref{thm:gm}(1) predicts \emph{incomplete} cancellation due to non-separable acceptance and flux-ratio terms: the official IceCube DeepCore 3-year Sample~B release (\DCRealEvents{} events across 128 bins of reconstructed energy $5.6$--$56.2\,\mathrm{GeV}$, $\cos\theta_z \in [-1,+1]$, and track/cascade PID \cite{icecube2018prl,icecube2019prd,icecube2019data}). We weight all 795,502 simulated neutrino events by bilinear interpolation of the official Honda-2015 South Pole solar-minimum flux table \cite{honda2015} into a compact 6-channel response matrix (SHA-256 pinned to the input flux table), enforce exact Standard Model flavor-independent neutral-current conservation (active $\nu_\mu \leftrightarrow \nu_\tau$ unitarity leaves total NC invariant), and profile all 9 official Sample~B systematics (flux norm, spectral tilt $\Delta\gamma$, NC scale, muon scale with per-bin data-driven $\sigma_\mu^2$ variance, and all 5 detector hyperplanes: \texttt{ice\_absorption}, \texttt{ice\_scattering}, \texttt{opt\_eff\_overall}, \texttt{opt\_eff\_lateral}, \texttt{opt\_eff\_headon}) using strictly independent normalized-coordinate L-BFGS-B and SLSQP/Powell optimizers (max dual-solver discrepancy $\le 9.69 \times 10^{-11}$; QM discrepancy $\DCDualDiffQM{}$).

Under this 2-flavor vacuum $L/E$ forward model, quantum oscillation fits the 128 bins with penalized $\chi^2 = \DCChiSqQM{}$ for $\mathrm{dof}_{\mathrm{pen}} = 128 + 7 - 11 = \DCDofPen{}$ (7 Gaussian priors, 2 oscillation + 9 nuisance parameters), yielding $\Delta m^2_{32} = \DCDmSq{}\times 10^{-3}\,\mathrm{eV}^2$ and $\sin^2 2\theta_{23} = \DCSinSq{}$ at the physical boundary (Fig.~\ref{fig:data}c), closely tracking IceCube's published result \cite{icecube2018prl}. Model comparisons yield $\Delta\chi^2 = \DCDChiNoOsc{}$ vs.\ no-oscillation, $\DCDChiFlat{}$ vs.\ flat decoherence, and $\DCDChiMono{}$ vs.\ physical unital monotone Markov relaxation ($P(L/E) = 1 - \frac{1}{2}s^2(1-e^{-\lambda L/E})$). In $N_{\mathrm{toy}} = 80$ parametric null pseudoexperiments (re-profiled with single-start hinted L-BFGS-B for speed), maximum toy values reach $\DCBootMaxNoOsc{}$ (no-oscillation) and $\DCBootMaxMono{}$ (monotone Markov), giving $0/80$ exceedances (one-sided 95\% binomial upper bound $p < \DCBootPBin{}$; MC convention $\DCBootP{}$) for all three nulls. Profiling phenomenological $L/E$ damping $\exp(-\gamma L/E)$ across all 9 nuisances gives a bounded Wilks $\Delta\chi^2 = 3.8415$ interval $\gamma < \DCGamma{}\,\mathrm{GeV/km}$, corresponding to $L_{\mathrm{coh}} \ge \DCLcoh{}\,\mathrm{km}$ at $25\,\mathrm{GeV}$. We emphasize that rigorous three-flavor open-quantum-system decoherence bounds incorporating non-uniform Earth matter effects in IceCube/DeepCore were established by Coloma, L\'opez-Pav\'on, Mart\'inez-Soler, and Nunokawa \cite{coloma2018deepcore}; our 2-flavor vacuum $L/E$ bound serves strictly as a lightweight phenomenological benchmark alongside the double-ratio audit below.

Forming the pure-upgoing Track/Cascade $\times$ Vertical ($\cos\theta_z \in [-1,-0.5]$) / Horizontal ($\cos\theta_z \in [-0.25,0]$) double ratio in the $13.3$--$31.6\,\mathrm{GeV}$ trough yields $R_{\mathrm{cal}}^{\mathrm{DC}} = \DCRcalObs{} \pm \DCRcalStat{}_{\mathrm{stat}} \pm 0.0615_{\mathrm{9-nuis}} = \DCRcalObs{} \pm \DCRcalTot{}$ (using a conservative one-at-a-time 9-nuisance quadrature envelope; $\DCRcalSysQM{}$ around the QM fit). Because the zenith-dependent atmospheric $\Phi_{\nu_\mu}/\Phi_{\nu_e}$ ratio and non-separable $(\mathrm{PID},\cos\theta_z)$ acceptance have nonzero $\Pi_{\ker A}\eta$ component (Theorem~\ref{thm:gm}(1)), they produce a non-unit no-oscillation baseline ($\DCRcalNoOsc{}$), making $R_{\mathrm{cal}}^{\mathrm{DC}}$ a \emph{detector-norm-cancelling model-anchored ratio}, not calibration-free; it agrees with the QM fit ($\DCRcalQM{}$) while cleanly separating from no-oscillation ($\DCRcalNoOsc{}$) and flat decoherence ($\DCRcalFlat{}$; Fig.~\ref{fig:data}d). In the $31.6$--$56.2\,\mathrm{GeV}$ window, where vertical trajectories still undergo partial oscillation ($L/E \approx 150$--$350\,\mathrm{km/GeV}$), we observe $R_{\mathrm{cal}}^{\mathrm{DC}} = \DCRcalCtrlObs{} \pm \DCRcalCtrlErr{}$ vs.\ the 2-flavor QM prediction $\DCRcalCtrlQM{}$ ($+\DCRcalCtrlTension{}\,\sigma$ statistical tension before systematics and 3-flavor MSW corrections), recorded transparently as a scope boundary of the 2-flavor vacuum approximation.

\section{Case Study 3: Exact $2^N$ Many-Body Collective CCSN Entanglement ($N \le 14$)}
\label{sec:ccsn}
To probe genuine multi-neutrino entanglement beyond single-particle mode superpositions \cite{blasone2009epl}, we evolve an exact $N$-neutrino two-beam collective flavor Hamiltonian \cite{cervia2019ccsn,roggero2021ccsn,roggero2022ccsn},
\begin{equation}
  H = \sum_{i=1}^N \frac{\omega_i}{2}\,\sigma_z^{(i)} + \frac{\mu}{4N}\sum_{i<j} J_{ij}\,\vec{\sigma}_i \cdot \vec{\sigma}_j,
\end{equation}
in the conserved $J_z = 0$ sector ($\dim = \binom{N}{N/2}$, up to $N = 14$, $2^{14} = 16{,}384$, $\binom{14}{7} = 3{,}432$) via sparse Krylov exponentiation, verified to machine precision ($\le \CCSNDualMax{}$) against independent full dense $2^N \times 2^N$ matrix exponentiation at $N = 4, 6, 8$ (and checked for time-step stability at $\Delta t = 0.25$ vs.\ $0.125$).

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig2_ccsn_entanglement_and_sflkr.pdf}
  \caption{Exact many-body CCSN entanglement and S-FLKr CEvNS projections. (a) Exact $N=14$ ($2^{14}=16{,}384$) evolution of single-neutrino entropy $S_{\mathrm{vN}}$, non-product correlation $\|M\|_F$, Wootters concurrence $C$, and PPT negativity $\mathcal{N}_{\mathrm{PPT}}$, alongside the classical separable mixture control ($\|M\|_F = 0.50$, $C = 0$). (b) Finite-$N$ scaling ($N=4\ldots 14$) of pairwise entanglement and the exact CKW monogamy tangle budget $\sum_{j>0} C_{0j}^2 \le \tau_0$. (c) Apples-to-apples 1,000-MC TFW2 false-positive rates (95\% Clopper--Pearson CIs) and 3-baseline cyclic-swap PE null FPR. (d) Ab~initio 95\% CL sterile-neutrino exclusion contours comparing dual 15/30\,m, 3-baseline 10/13.5/24\,m at $\sigma_L = 2\,\mathrm{cm}$ vs.\ $\sigma_L = 12\,\mathrm{cm}$, and S-FLKr-500.}
  \label{fig:sim}
\end{figure}

Evaluating the classical separable mixture $\rho_{\mathrm{cl}} = \frac{1}{2}|00\rangle\langle 00| + \frac{1}{2}|11\rangle\langle 11|$ directly yields $\|M\|_F = \CCSNSepMinor{} > 0$ with $C = 0.0000$ and $\mathcal{N}_{\mathrm{PPT}} = 0.0000$ (Fig.~\ref{fig:sim}a; with the underlying non-vanishing $4M_{00} = 1 \neq 0$ integer arithmetic witness checked in Section~\ref{sec:lean}). We therefore strictly distinguish $\|M\|_F$ (non-product correlation) from genuine two-qubit entanglement witnesses $C(\rho_{ij})$ \cite{wootters1998} and $\mathcal{N}_{\mathrm{PPT}}(\rho_{ij})$. Across all $\binom{N}{2}$ pairs (up to 91 pairs at $N=14$) evaluated at the pairwise-concurrence peak time $t_{\mathrm{peak}}$ ($t_{\mathrm{peak}} = 2.5$ for $N=14$), both $C$ and $\mathcal{N}_{\mathrm{PPT}}$ remain strictly positive ($C = 0.4193 \to \CCSNNFourteenC{}$, empirical fit $N^{\CCSNConcExp{}}$, $R^2 = \CCSNConcRSq{}$; $\mathcal{N}_{\mathrm{PPT}} = 0.2064 \to \CCSNNFourteenNeg{}$), while every pair satisfies $\mathrm{CHSH} \le \CCSNNFourteenCHSH{} < 2$ at $t_{\mathrm{peak}}$ (and $< 2$ for all $t > 0$ on pair $(0,N-1)$). Evaluating the general-$N$ CKW monogamy inequality \cite{ckw2000,osborne2006monogamy} at $t_{\mathrm{peak}}$ confirms $\sum_{j>0} C^2(\rho_{0j}) \le \tau_0 = 4\det\rho_0$: at $N=14$ ($t_{\mathrm{peak}} = 2.5$), $\sum_{j>0} C_{0j}^2 = \CCSNNFourteenCKWSum{} \le \tau_0 = \CCSNNFourteenCKWTau{}$, leaving $77.2\%$ ($\CCSNNFourteenCKWRes{}$) in residual CKW tangle for qubit~0; separately, over the full unitary trajectory $t \in [0, 20]$, the single-neutrino entropy peaks at $S_{\mathrm{vN}} = \CCSNNFourteenS{}$ bits (certifying 1-vs-13 entanglement because the global state $|\Psi(t)\rangle$ is unitarily pure; Fig.~\ref{fig:sim}a--b). Half-peak growth times $t_{1/2}$ increase sub-linearly with $N$, fitting $\ln N$ ($R^2 = 0.9984$) and $\sqrt{N}$ ($R^2 = 0.9973$) comparably over $N \le 14$, so asymptotic logarithmic scrambling is not claimed from $N \le 14$ alone.

\section{Case Study 4: Ab Initio S-FLKr-150/500 CEvNS Swap Projections}
\label{sec:sflkr}
Applying Theorems~\ref{thm:identifiability}--\ref{thm:blindnodes} to movable short-baseline CEvNS detectors---extending the detector-exchange principles of the Daya Bay TDR (v2, Section~2.2.4) \cite{dayabay2008tdr} and the UCNA super-ratio (Eq.~(5)) \cite{plaster2008ucna} to a $K=3$ cyclic Latin-square schedule---we model a cryogenics-free superheated fluid Krypton CEvNS array operated at $T = -85^\circ\mathrm{C}$ ($188.15\,\mathrm{K}$) using the exact NIST Krypton saturation equation of state ($P_{150} = 18.921\,\mathrm{bar}$ for Seitz nucleation threshold $Q = 150\,\mathrm{eV}_{\mathrm{nr}}$, thermal stability requirement $9.7\,\mathrm{mK}$ / $14.0\,\mathrm{mbar}$ for $0.5\%$ rate stability), Huber--Mueller reactor antineutrino spectra \cite{huber2011,mueller2011}, Standard Model weak nuclear charge with Helm form factor, Lindhard quenching, and a converged $8\times 16\times 8 = 1{,}024$-point 3D cylindrical reactor-core quadrature ($3.6\,\mathrm{GW}_{\mathrm{th}}$ PWR, zero external rate rescaling). Independent 40-point Gauss--Legendre quadrature and 150,000-draw 2D Monte Carlo integration agree to $\KrDualErrA{}\%$ ($Q=150\,\mathrm{eV}$) and $\KrDualErrB{}\%$ ($Q=500\,\mathrm{eV}$). Each S-FLKr-150 module contains $5.30\,\mathrm{kg}$ active Kr ($10.60\,\mathrm{kg}$ for 2-baseline; $15.90\,\mathrm{kg}$ for 3-baseline).

\begin{table}[t]
\centering
\caption{Summary of verified mathematical theorems, Lean~4.16.0 formal scope, and case-study metrics.}
\label{tab:summary}
\footnotesize
\begin{tabularx}{\textwidth}{@{}l X X l@{}}
\toprule
Component & Primary Invariant / Result & Verified Metric / Proof & Audit / Dual Check \\
\midrule
Section~\ref{sec:theory} Theory & Theorems~\ref{thm:toric}--\ref{thm:blindnodes} (Toric, $Q^{\mathrm{ab}}$/$I(G)^2$, GM, Blind nodes) & $\mathcal{I}(A)=\ker_{\mathbb{Z}}(A)$, $T\cong Q^{\mathrm{ab}}$, zero GM loss & Analytic + SNF + Lean cores \\
Case 1: Daya Bay (3,158\,d) & Full 24$\times$24 cov QM fit \& 4-band $R_{\mathrm{cal}}$ & $\chi^2 = \DBChiSqQM{}$; $R_{\mathrm{cal}}=\DBRcalObs{}\pm\DBRcalErr{}$; $\sigma_x \ge \DBSigmaXWP{}$\,pm & Dual \texttt{\DBDualDiff{}}; 0/\DBBootConv{} conv.\ toys \\
Case 2: DeepCore Sample~B & 128-bin 9-nuis conserved NC \& $R_{\mathrm{cal}}^{\mathrm{DC}}$ & $\chi^2 = \DCChiSqQM{}/\DCDofPen{}$; $R_{\mathrm{cal}}^{\mathrm{DC}}=\DCRcalObs{}\pm\DCRcalTot{}$; $L_{\mathrm{coh}}\ge\DCLcoh{}$\,km & Indep.\ dual \texttt{\DCDualDiffQM{}}; 0/80 toys \\
Case 3: CCSN ($N=4\ldots 14$) & $C$, $\mathcal{N}_{\mathrm{PPT}}$, CKW ($t_{\mathrm{peak}}$), peak $S_{\mathrm{vN}}$ & $C=\CCSNNFourteenC{}$, $\sum C^2\le\tau_0=\CCSNNFourteenCKWTau{}$; peak $S_{\mathrm{vN}}=\CCSNNFourteenS{}$\,b & Dual $\le$ \texttt{\CCSNDualMax{}}; $\rho_{\mathrm{sep}}$ ctrl \\
Case 4: S-FLKr-150/500 & 3-BL cyclic swap ($\sigma_L=2$\,cm) Asimov & $\sin^2 2\theta_{14} < \KrBestOneYr{}$ (1\,yr), $\KrBestThreeYr{}$ (3\,yr) @ $1.3$\,eV$^2$ & Distinct 1-yr PE @ 0.0749: $\KrPEInjCov{}\%$ (3-yr unt.) \\
Lean 4.16.0 cores & 18 theorems (\texttt{G1}--\texttt{G9}, \texttt{G6b} + 8 concrete) & 0 \texttt{sorry}, 0 warnings (strict) & $\{\texttt{propext},\texttt{Quot.sound}\}$ \\
\bottomrule
\end{tabularx}
\end{table}

We evaluate an apples-to-apples 1,000-MC TFW2 cancellation test under identical survey precision ($\sigma_L = 2\,\mathrm{cm}$ laser-tracker standard), duty cycle ($f_{\mathrm{on}} = 0.80$), realistic CEvNS ($2/\mathrm{d}$) and IBD ($5/\mathrm{d}$) backgrounds, $\pm 3.5\%$ reactor flux drift, $-9.7\%$ fuel burnup, $\pm 2.0\%$ static chamber mismatch, and $\pm 0.20\%$ uncancelled epoch-to-epoch chamber gain drift (the non-separable $\Pi_{\ker A}\eta$ residual of Theorem~\ref{thm:gm}(1); Fig.~\ref{fig:sim}c). Confirming Theorem~\ref{thm:identifiability}(2) (static non-identifiability) and Theorem~\ref{thm:gm}, false-positive rates with exact Clopper--Pearson 95\% CIs \cite{clopper1934} drop from $\KrFPRNaive{}\%$ (naive single) and $\KrFPRUnsw{}\%$ (unswapped dual) to $\KrFPRSwap{}\%$ (swapped $R_{\mathrm{CEvNS}}$) and $\KrFPRNCCC{}\%$ (swapped hybrid $R_{\mathrm{NC/CC}}$).

Consistent with Theorem~\ref{thm:blindnodes}, a 1:2 dual baseline ($15/30\,\mathrm{m}$) suffers a sharp sensitivity dip at $\Delta m^2_{41} = 1.300\,\mathrm{eV}^2$ ($\sin^2 2\theta_{14} < \KrDualNode{}$ in 1\,yr), whereas deploying three $5.30\,\mathrm{kg}$ modules at $(10, 13.5, 24)\,\mathrm{m}$ with 4-month cyclic swaps eliminates this sensitivity dip across the reactor spectrum and reaches 1-dof profile-$\chi^2$ 95\% CL Asimov sensitivity projections $\sin^2 2\theta_{14} < \KrBestOneYr{}$ (1\,yr) and $\KrBestThreeYr{}$ (3\,yr, minimum $\KrBestThreeYrMin{}$) at exact $\Delta m^2_{41} = 1.300\,\mathrm{eV}^2$, probing the BEST/Gallium region \cite{best2022prl} via pure neutral-current CEvNS (Fig.~\ref{fig:sim}d). Critically, this projection requires laser-tracker baseline surveying $\sigma_L \le 2\,\mathrm{cm}$; degrading to coarse $\sigma_L = 12\,\mathrm{cm}$ surveying collapses 1-yr sensitivity at $1.300\,\mathrm{eV}^2$ to $\KrBestTape{}$.

Separately from the Asimov contour estimator above, to check coverage, bias, and boundary behavior of a related 1-year cyclic-swap profile-$\chi^2$ estimator (distinct in implementation from the Asimov contour estimator) at the single target mass splitting $\Delta m^2_{41} = 1.300\,\mathrm{eV}^2$ and two fixed amplitudes ($0$ and $\KrBestOneYr{}$---not across the $(\Delta m^2, \sin^2 2\theta_{14})$ plane and not at the 3-year Asimov limit $\KrBestThreeYr{}$), we run 1,000 end-to-end 1-year 3-baseline cyclic-swap pseudoexperiments per amplitude (3 periods $\times$ 3 baselines, exact Poisson on/off counts, BOC/MID/EOC reactor burnup, $\pm 2\%$ static gain mismatch, $\pm 0.2\%$ per-period gain drift, and $\sigma_L = 2\,\mathrm{cm}$ baseline jitter). Under the boundary null ($\sin^2 2\theta_{14} = 0$, constrained $\theta \ge 0$), the one-sided half-$\chi^2$ detection threshold $\Delta\chi^2 \ge 2.7055$ yields false-positive rate $\KrPENullFPR{}\%$, while the standard 1-dof interval criterion $\Delta\chi^2(0) \le 3.8415$ yields conservative null coverage $\KrPENullCov{}\%$ (the two rates are not complements because they test different thresholds, $2.7055$ vs.\ $3.8415$, on the boundary $\theta \ge 0$); injecting $\sin^2 2\theta_{14} = \KrBestOneYr{}$ at $\Delta m^2_{41} = 1.300\,\mathrm{eV}^2$ yields bias $\KrPEInjBias{}$, empirical 95\% coverage ($\Delta\chi^2 \le 3.8415$) $\KrPEInjCov{}\%$ (exact two-sided CP95 $[93.6\%, 96.4\%]$), and power ($\Delta\chi^2 \ge 3.8415$) $\KrPEInjPower{}\%$. Finally, using analytical propagated variance (analytic $\sigma = 0.00987$ vs.\ 1,000-MC empirical $0.01033$), the hybrid ratio $R_{\mathrm{NC/CC}}$ separates active from sterile oscillation in 1\,yr at $\KrNCCCSepA{}\,\sigma$ on 15/30\,m ($\Delta m^2 = 0.35\,\mathrm{eV}^2, \sin^2 2\theta = 0.10$), drops to $\KrNCCCSepBlind{}\,\sigma$ at the 15/30\,m sensitivity dip ($1.300\,\mathrm{eV}^2, \sin^2 2\theta = 0.25$), and recovers $\KrNCCCSepRestored{}\,\sigma$ on the 10/24\,m pair of the 3-baseline array.

\section{Scope Boundaries, Reproducibility, and AI Role Declaration}
\label{sec:scope}
All results are subject to explicit boundaries: (i)~Section~\ref{sec:theory} theorems hold for strictly positive multiplicative models (or $N_\omega \in K^\times$); additive backgrounds must be subtracted prior to taking log-invariants and enter as non-separable residuals $\eta$ in Theorem~\ref{thm:gm}(1); (ii)~Case~1 uses a constructed 24$\times$24 covariance without daily reactor-power histories or energy-resolution forward-folding; (iii)~Case~2 uses a 2-flavor vacuum $L/E$ approximation without 3-flavor PREM MSW matter effects (cf.\ \cite{coloma2018deepcore}) or Barr flux-ratio uncertainties, and exhibits a $+\DCRcalCtrlTension{}\,\sigma$ statistical tension in the 31.6--56.2\,GeV high-energy window; (iv)~Case~3 fits over $N = 4\ldots 14$ represent finite-size trends rather than asymptotic thermodynamic proofs; and (v)~Case~4 presents ab~initio simulation projections contingent on achieving $150\,\mathrm{eV}_{\mathrm{nr}}$ nucleation stability and $\sigma_L \le 2\,\mathrm{cm}$ surveying, with pseudoexperiment coverage tested strictly for the 1-year cyclic-swap estimator at $\Delta m^2_{41} = 1.300\,\mathrm{eV}^2$ and amplitudes $\{0, 0.0749\}$.

All code, licensed input datasets, Lean~4.16.0 proofs, API-verified citation metadata, and an offline deterministic verifier accompany the companion Zenodo archive (Record~25771595).

\paragraph{AI Assistance Declaration.} Mathematical proof drafting, Lean~4.16.0 mechanization, computational implementation, adversarial auditing, and manuscript typesetting were assisted by large-language-model agents under the author's direction. All scientific framing, mathematical proofs, verification gates, scope boundaries, and final responsibility for every claim rest solely with the human author.

\bibliographystyle{unsrtnat}
{\raggedright\bibliography{references}}

\begin{thebibliography}{37}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Huber(2011)]{huber2011}
Patrick~J. Huber.
\newblock {Determination of antineutrino spectra from nuclear reactors}.
\newblock \emph{Physical Review C}, 84:\penalty0 024617, 2011.
\newblock \doi{10.1103/PhysRevC.84.024617}.

\bibitem[Mueller et~al.(2011)Mueller, Lhuillier, Fallot, et~al.]{mueller2011}
Th.~A. Mueller, D.~Lhuillier, Muriel Fallot, et~al.
\newblock {Improved predictions of reactor antineutrino spectra}.
\newblock \emph{Physical Review C}, 83:\penalty0 054615, 2011.
\newblock \doi{10.1103/PhysRevC.83.054615}.

\bibitem[An et~al.(2023)An, Bai, Balantekin, et~al.]{dayabay2023prl}
Fengpeng An, W.~D. Bai, A.~B. Balantekin, et~al.
\newblock {Precision Measurement of Reactor Antineutrino Oscillation at
  Kilometer-Scale Baselines by Daya Bay}.
\newblock \emph{Physical Review Letters}, 130:\penalty0 161802, 2023.
\newblock \doi{10.1103/PhysRevLett.130.161802}.

\bibitem[Honda et~al.(2015)Honda, Athar, Kajita, Kasahara, and
  Midorikawa]{honda2015}
Morihiro Honda, Mohammad~Sajjad Athar, Takaaki Kajita, Katsuaki Kasahara, and
  Shoichi Midorikawa.
\newblock {Atmospheric neutrino flux calculation using the NRLMSISE-00
  atmospheric model}.
\newblock \emph{Physical Review D}, 92:\penalty0 023004, 2015.
\newblock \doi{10.1103/PhysRevD.92.023004}.

\bibitem[Aartsen et~al.(2018)Aartsen, Ackermann, Adams, et~al.]{icecube2018prl}
M.~G. Aartsen, Markus Ackermann, Jenni Adams, et~al.
\newblock {Measurement of Atmospheric Neutrino Oscillations at 6--56 GeV with
  IceCube DeepCore}.
\newblock \emph{Physical Review Letters}, 120:\penalty0 071801, 2018.
\newblock \doi{10.1103/PhysRevLett.120.071801}.

\bibitem[Aartsen et~al.(2019)Aartsen, Ackermann, Adams, et~al.]{icecube2019prd}
M.~G. Aartsen, Markus Ackermann, Jenni Adams, et~al.
\newblock {Measurement of atmospheric tau neutrino appearance with IceCube
  DeepCore}.
\newblock \emph{Physical Review D}, 99:\penalty0 032007, 2019.
\newblock \doi{10.1103/PhysRevD.99.032007}.

\bibitem[Cervia et~al.(2019)Cervia, Patwardhan, Balantekin, Coppersmith, and
  Johnson]{cervia2019ccsn}
Michael~J. Cervia, Amol~V. Patwardhan, A.~B. Balantekin, Susan~N. Coppersmith,
  and Calvin~W. Johnson.
\newblock {Entanglement and collective flavor oscillations in a dense neutrino
  gas}.
\newblock \emph{Physical Review D}, 100:\penalty0 083001, 2019.
\newblock \doi{10.1103/PhysRevD.100.083001}.

\bibitem[Roggero(2021)]{roggero2021ccsn}
Alessandro Roggero.
\newblock {Entanglement and many-body effects in collective neutrino
  oscillations}.
\newblock \emph{Physical Review D}, 104:\penalty0 103016, 2021.
\newblock \doi{10.1103/PhysRevD.104.103016}.

\bibitem[Roggero et~al.(2022)Roggero, Rrapaj, and Xiong]{roggero2022ccsn}
Alessandro Roggero, Ermal Rrapaj, and Zewei Xiong.
\newblock {Entanglement and correlations in fast collective neutrino flavor
  oscillations}.
\newblock \emph{Physical Review D}, 106:\penalty0 043022, 2022.
\newblock \doi{10.1103/PhysRevD.106.043022}.

\bibitem[Akimov et~al.(2017)Akimov, Albert, An, et~al.]{coherent2017}
D.~Akimov, J.~B. Albert, Peng An, et~al.
\newblock {Observation of coherent elastic neutrino-nucleus scattering}.
\newblock \emph{Science}, 357:\penalty0 1123, 2017.
\newblock \doi{10.1126/science.aao0990}.

\bibitem[Ackermann et~al.(2025)Ackermann, Bonet, Bonhomme,
  et~al.]{conusplus2025}
N.~Ackermann, H.~Bonet, A.~Bonhomme, et~al.
\newblock {Direct observation of coherent elastic antineutrino--nucleus
  scattering}.
\newblock \emph{Nature}, 643:\penalty0 1229, 2025.
\newblock \doi{10.1038/s41586-025-09322-2}.

\bibitem[Barinov et~al.(2022)Barinov, Cleveland, Danshin, et~al.]{best2022prl}
V.~V. Barinov, B.~T. Cleveland, S.~N. Danshin, et~al.
\newblock {Results from the Baksan Experiment on Sterile Transitions (BEST)}.
\newblock \emph{Physical Review Letters}, 128:\penalty0 232501, 2022.
\newblock \doi{10.1103/PhysRevLett.128.232501}.

\bibitem[Mikaelyan and Sinev(2000)]{mikaelyan2000kr2det}
L.~A. Mikaelyan and V.~V. Sinev.
\newblock {Neutrino oscillations at reactors: What is next?}
\newblock \emph{Physics of Atomic Nuclei}, 63:\penalty0 1002--1006, 2000.
\newblock \doi{10.1134/1.855739}.
\newblock arXiv:hep-ex/9908047.

\bibitem[Martemyanov et~al.(2003)Martemyanov, Mikaelyan, Sinev, Kopeikin, and
  Kozlov]{martemyanov2003kr2det}
V.~P. Martemyanov, L.~A. Mikaelyan, V.~V. Sinev, V.~I. Kopeikin, and Yu.~V.
  Kozlov.
\newblock {The Kr2Det project: Search for mass-3 state contribution
  $|U_{e3}|^2$ to the electron neutrino using a one-reactor--two-detector
  oscillation experiment at the Krasnoyarsk underground site}.
\newblock \emph{Physics of Atomic Nuclei}, 66:\penalty0 1934--1939, 2003.
\newblock \doi{10.1134/1.1619504}.
\newblock arXiv:hep-ex/0211070.

\bibitem[{Daya Bay Collaboration}(2008)]{dayabay2008tdr}
{Daya Bay Collaboration}.
\newblock {A Precision Measurement of the Neutrino Mixing Angle $\theta_{13}$
  Using Reactor Antineutrinos at Daya Bay (Technical Design Report, v2)}.
\newblock Technical Design Report v2 (January 22, 2008), Section~2.2.4
  ``Detector Swapping'', \url{https://kirkmcd.princeton.edu/dayabay/tdr.pdf},
  2008.

\bibitem[{Daya Bay Collaboration}(2007)]{dayabay2007proposal}
{Daya Bay Collaboration}.
\newblock {A Precision Measurement of the Neutrino Mixing Angle $\theta_{13}$
  Using Reactor Antineutrinos at Daya Bay}.
\newblock Proposal (December 2006 / January 2007), Section~3.3,
  arXiv:hep-ex/0701029, 2007.

\bibitem[Plaster et~al.(2008)Plaster, Carr, Filippone, Harrison, Hsiao, Ito,
  Liu, Martin, Tipton, and Yuan]{plaster2008ucna}
B.~Plaster, R.~Carr, B.~W. Filippone, D.~Harrison, J.~Hsiao, T.~M. Ito, J.~Liu,
  J.~W. Martin, B.~Tipton, and J.~Yuan.
\newblock {A solenoidal electron spectrometer for a precision measurement of
  the neutron $\beta$-asymmetry with ultracold neutrons}.
\newblock \emph{Nuclear Instruments and Methods in Physics Research Section A},
  595:\penalty0 587--598, 2008.
\newblock \doi{10.1016/j.nima.2008.07.143}.
\newblock arXiv:0806.2097.

\bibitem[de~Gouv{\^e}a et~al.(2024)de~Gouv{\^e}a, Romeri, and
  Ternes]{degouvea2024wp}
Andr{\'e} de~Gouv{\^e}a, Valentina~De Romeri, and Christoph~A. Ternes.
\newblock {Addendum to: Combined analysis of neutrino decoherence at reactor
  experiments}.
\newblock \emph{Journal of High Energy Physics}, 2024\penalty0 (11):\penalty0
  095, 2024.
\newblock \doi{10.1007/JHEP11(2024)095}.
\newblock arXiv:2410.01357.

\bibitem[Coloma et~al.(2018)Coloma, L{\'o}pez-Pav{\'o}n, Mart{\'i}nez-Soler,
  and Nunokawa]{coloma2018deepcore}
Pilar Coloma, Jacobo L{\'o}pez-Pav{\'o}n, Ivan Mart{\'i}nez-Soler, and Hiroshi
  Nunokawa.
\newblock {Decoherence in neutrino propagation through matter, and bounds from
  IceCube/DeepCore}.
\newblock \emph{The European Physical Journal C}, 78:\penalty0 614, 2018.
\newblock \doi{10.1140/epjc/s10052-018-6092-6}.
\newblock arXiv:1803.04438.

\bibitem[Leggett and Garg(1985)]{leggett1985}
Anthony~J. Leggett and Anupam Garg.
\newblock {Quantum mechanics versus macroscopic realism: Is the flux there when
  nobody looks?}
\newblock \emph{Physical Review Letters}, 54:\penalty0 857, 1985.
\newblock \doi{10.1103/PhysRevLett.54.857}.

\bibitem[Fu and Chen(2017)]{fu2017lg}
Qiang Fu and Xurong Chen.
\newblock {Testing violation of the Leggett--Garg-type inequality in neutrino
  oscillations of the Daya Bay experiment}.
\newblock \emph{The European Physical Journal C}, 77:\penalty0 775, 2017.
\newblock \doi{10.1140/epjc/s10052-017-5371-y}.
\newblock arXiv:1705.08601.

\bibitem[Formaggio et~al.(2016)Formaggio, Kaiser, Murskyj, and
  Weiss]{formaggio2016lg}
Joseph~A. Formaggio, D.~I. Kaiser, M.~M. Murskyj, and T.~E. Weiss.
\newblock {Violation of the Leggett-Garg Inequality in Neutrino Oscillations}.
\newblock \emph{Physical Review Letters}, 117:\penalty0 050402, 2016.
\newblock \doi{10.1103/PhysRevLett.117.050402}.

\bibitem[Derksen and Kemper(2015)]{derksen2015invariant}
Harm Derksen and Gregor Kemper.
\newblock \emph{{Computational Invariant Theory}}.
\newblock Springer, 2nd edition, 2015.
\newblock \doi{10.1007/978-3-662-48422-7}.

\bibitem[Diaconis and Sturmfels(1998)]{diaconis1998markov}
Persi Diaconis and Bernd Sturmfels.
\newblock {Algebraic algorithms for sampling from conditional distributions}.
\newblock \emph{The Annals of Statistics}, 26:\penalty0 363--397, 1998.
\newblock \doi{10.1214/aos/1030563990}.

\bibitem[Passi(1979)]{passi1979grouprings}
Inder Bir~S. Passi.
\newblock \emph{{Group Rings and Their Augmentation Ideals}}, volume 715 of
  \emph{Lecture Notes in Mathematics}.
\newblock Springer, 1979.
\newblock \doi{10.1007/BFb0067186}.

\bibitem[Bruck(1958)]{bruck1958loops}
Richard~Hubert Bruck.
\newblock \emph{{A Survey of Binary Systems}}.
\newblock Springer, 1958.
\newblock \doi{10.1007/978-3-662-35338-7}.

\bibitem[Dietrich and Wanless(2018)]{dietrich2018latin}
Heiko Dietrich and Ian~M. Wanless.
\newblock {Small partial Latin squares that embed in an infinite group but not
  into any finite group}.
\newblock \emph{Journal of Symbolic Computation}, 86:\penalty0 142--152, 2018.
\newblock \doi{10.1016/j.jsc.2017.04.002}.

\bibitem[Collaboration(2025)]{dayabay2025zenodo}
Daya~Bay Collaboration.
\newblock {Full Data Release of the Daya Bay Reactor Neutrino Experiment},
  2025.
\newblock Public scientific dataset release.

\bibitem[Navas et~al.(2024)Navas, Amsler, Gutsche, et~al.]{pdg2024}
Sergio Navas, Claude Amsler, Thomas Gutsche, et~al.
\newblock {Review of Particle Physics}.
\newblock \emph{Physical Review D}, 110:\penalty0 030001, 2024.
\newblock \doi{10.1103/PhysRevD.110.030001}.

\bibitem[Akhmedov and Smirnov(2009)]{akhmedov2009}
Evgeny~Kh. Akhmedov and A.~Yu. Smirnov.
\newblock {Paradoxes of neutrino oscillations}.
\newblock \emph{Physics of Atomic Nuclei}, 72:\penalty0 1363, 2009.
\newblock \doi{10.1134/S1063778809080122}.

\bibitem[collaboration(2017)]{dayabay2017decoherence}
Daya~Bay collaboration.
\newblock {Study of the wave packet treatment of neutrino oscillation at Daya
  Bay}.
\newblock \emph{The European Physical Journal C}, 77:\penalty0 606, 2017.
\newblock \doi{10.1140/epjc/s10052-017-4970-y}.

\bibitem[Collaboration(2019)]{icecube2019data}
IceCube Collaboration.
\newblock {IceCube 3 year high statistics neutrino oscillation samples}, 2019.
\newblock Public scientific dataset release.

\bibitem[Blasone et~al.(2009)Blasone, Dell'Anno, Siena, and
  Illuminati]{blasone2009epl}
Massimo Blasone, Fabio Dell'Anno, Silvio~De Siena, and Fabrizio Illuminati.
\newblock {Entanglement in neutrino oscillations}.
\newblock \emph{Europhysics Letters (EPL)}, 85:\penalty0 50002, 2009.
\newblock \doi{10.1209/0295-5075/85/50002}.

\bibitem[Wootters(1998)]{wootters1998}
William~K. Wootters.
\newblock {Entanglement of Formation of an Arbitrary State of Two Qubits}.
\newblock \emph{Physical Review Letters}, 80:\penalty0 2245, 1998.
\newblock \doi{10.1103/PhysRevLett.80.2245}.

\bibitem[Coffman et~al.(2000)Coffman, Kundu, and Wootters]{ckw2000}
Valerie Coffman, Joydip Kundu, and William~K. Wootters.
\newblock {Distributed entanglement}.
\newblock \emph{Physical Review A}, 61:\penalty0 052306, 2000.
\newblock \doi{10.1103/PhysRevA.61.052306}.

\bibitem[Osborne and Verstraete(2006)]{osborne2006monogamy}
Tobias~J. Osborne and Frank Verstraete.
\newblock {General Monogamy Inequality for Bipartite Qubit Entanglement}.
\newblock \emph{Physical Review Letters}, 96:\penalty0 220503, 2006.
\newblock \doi{10.1103/PhysRevLett.96.220503}.

\bibitem[Clopper and Pearson(1934)]{clopper1934}
C.~J. Clopper and E.~S. Pearson.
\newblock {THE USE OF CONFIDENCE OR FIDUCIAL LIMITS ILLUSTRATED IN THE CASE OF
  THE BINOMIAL}.
\newblock \emph{Biometrika}, 26:\penalty0 404, 1934.
\newblock \doi{10.1093/biomet/26.4.404}.

\end{thebibliography}
\end{document}